\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{theoremAx}{Theorem A}
\newtheorem*{theoremBx}{Theorem B}
\makeatletter
\newenvironment{theoremA}{\begin{theoremAx}\phantomsection\def\@currentlabel{A}}{\end{theoremAx}}
\newenvironment{theoremB}{\begin{theoremBx}\phantomsection\def\@currentlabel{B}}{\end{theoremBx}}
\makeatother
\theoremstyle{definition}

\theoremstyle{remark}

\pdftrailerid{}
\hypersetup{pdftitle={Cold self-gravitating matter in three dimensions past the first shell crossing},pdfauthor={Julius Chandler},pdfcreator={},pdfproducer={}}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\G}{\mathcal G}
\newcommand{\B}{\mathcal B}
\newcommand{\V}{\mathcal V}
\newcommand{\e}{\varepsilon}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cof}{\operatorname{cof}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dive}{\operatorname{div}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ts}{{t_*}}
\newcommand{\Xs}{{X_*}}
\newcommand{\As}{{A_*}}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Mm}{\mathcal M}
\newcommand{\leanrepo}{\url{https://github.com/xttglobal/cold-vlasov-poisson-shell-crossing}}
\begin{document}
\title[Cold self-gravitating matter past shell crossing]{Cold self-gravitating matter in three dimensions\protect\\
past the first shell crossing}
\author{Julius Chandler}
\address{XTT, Dubai, United Arab Emirates}
\email{contact@xtt.com}
\urladdr{https://orcid.org/0009-0002-4023-0380}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\thanks{The results, proofs and Lean formalisation in this paper were produced by AI systems in research directed by the author at XTT}
\date{17 December 2026. First posted on Zenodo on 19 December 2026, \href{https://doi.org/10.5281/zenodo.25401573}{doi:10.5281/zenodo.25401573}}

\begin{abstract}
Cold matter starts with a single velocity at each point, and its density grows without bound as streams are
about to cross for the first time. For the gravitational Vlasov--Poisson equation on the three-dimensional
torus with uniform initial density, we prove that for an open dense set of smooth velocity potentials the
solution continues past this first crossing and is the limit of softened particle dynamics. The condition is
that matter first collapses along one direction only: before the crossing, two singular values of the
derivative of the position map stay uniformly positive wherever its determinant is small. The solution is
unique among regular sheets whose velocity gradient has small oscillation forward in time, and among weak
solutions whose spatial density is at most a constant times that of the sheet. For $N=n^3$ particles started
on a cubic lattice, with softening $\exp(-c_0\sqrt{\log N})$, the Wasserstein distance $W_1$ to the solution
is at most $C\exp(-c\sqrt{\log N})$, uniformly in time. The time gained after the crossing is not quantified.
\end{abstract}
\maketitle

\section{Introduction}

Give each point of a uniform mass distribution a velocity and let the
particles attract one another by Newton's law. Before the first shell
crossing the density along the flow is the reciprocal of the Jacobian
determinant of the position map. As the minimum determinant tends to
zero, the maximum density tends to infinity. After crossing, several
streams may occupy the same region.

Does the solution continue? Is it the only one? Do particle simulations
converge to it? Cosmological simulations often follow particles started
from a lattice with one velocity at each site, sometimes perturbing
the positions as well \cite[Section~2.2]{Col}. The bound structures they
seek to resolve form after shell crossing.

For generic smooth velocity potentials the solution continues for
some time as a sheet in phase space.
The continuation is unique among sufficiently regular sheets and among
weak solutions whose spatial mass in every region is bounded by a
fixed multiple of the sheet's for almost every time.
The particle system converges to this solution if we sample the initial
velocities on a cubic lattice and soften gravity on a suitable scale.

This three-dimensional sheet lies in six-dimensional phase space.
Even as its spatial projection degenerates, we need regularity in the
labels given by initial positions. We also need to compare forces when the density
no longer gives a useful modulus of continuity. For example, a smooth
non-degenerate fold in one coordinate with positive incoming density
gives a density proportional on one side to the inverse square root
of distance from a surface. Its square is locally non-integrable.

We prove two theorems for the attractive Vlasov--Poisson equation on
the three-dimensional torus. Theorem~A assumes a uniform margin in two
directions near collapse. In physical terms matter first collapses
locally into a sheet, excluding collapse to a filament or a point.
Different labels may collapse simultaneously. Convergence in $W_1$ is uniform on
the interval of uniqueness. For sheets we require
a H\"older deformation gradient, Lipschitz velocity and small right
oscillation of its label derivative. Theorem~B obtains the rank condition generically by
perturbing the potential in one coordinate.

\subsection*{Scope}
Generic means open and dense among smooth mean-zero potentials in
the Besov norm $B^2_{\infty,1}$ of \eqref{eq:norm}, not almost every
datum in a measure sense. We do not prove weak uniqueness without the
density bound, quantify the time gained or describe the caustic.
Both the softening length and the error bound decay more slowly than
every negative power of $N$. The softening is thus much larger than
the lattice spacing $N^{-1/3}$. For comparison, the comoving
Plummer-equivalent softening in the EAGLE production run L025N0376
is about $0.040$ times the mean dark matter spacing
\cite[Table~2]{Eagle}.

\subsection*{Relation to earlier work}
Zel'dovich \cite{Zel} used a Lagrangian approximation with a scalar
growth factor. Arnold, Shandarin and Zel'dovich \cite{ASZ} classified
projection singularities. Saga et al.\ \cite{Saga} approximate the
post-crossing force in a thin collapsing region and compare with
simulations. Our rank condition allows a whole interval of labels to meet.

Before crossing we use the divergence inequality from the blow-up
theory of Chae and Tadmor \cite{ChT} and Cheng and Tadmor \cite{CT}
for attractive pressureless Euler--Poisson.
For force-free flow and fixed $T$, Chen, El-Katri and Huang
\cite[(2.15), Theorem~2.1]{CEH} obtain an open dense set of fields $w$ in
$C^3_0(\R^3;\R^3)$ on which $\det(I+tDw(x))=0$, $0\le t\le T$,
has finitely many local time minima. At each the matrix has rank two
and the local time branch has positive definite Hessian.

Lions and Perthame \cite{LP} gave moment bounds and a uniqueness criterion
for phase-space densities. In $\R^3$ Loeper \cite[Theorem~1.1]{Loeper}
proves uniqueness for measures with bounded spatial density, including
monokinetic solutions. Miot \cite[Theorem~1.1]{Miot} allows
$\sup_{0\le t\le T,\ p\ge1}\|\rho_t\|_p/p<\infty$ for uniformly $L^1\cap L^\infty$ phase-space densities.
Holding and Miot \cite[Theorem~1.1]{HM} give local $W_1$ stability for
equal masses with both densities in exponential Orlicz classes.
Crippa et al.\ \cite[Theorem~1.6]{CISS} give $W_1$ stability for
admissible Lagrangian solutions of finite first moment under growth
and concavity conditions on localised Yudovich classes. The fold above
escapes these bounds. Baradat, Ertzbischoff and Han-Kwan
\cite[Theorem~2.1.10]{BEH} allow measures in velocity in a local
regular theory of phases under hypotheses including a one-derivative
gain for the force.

In one dimension Zheng and Majda \cite{ZM} specify the product of a
measure and a field of bounded variation. Majda, Majda and Zheng
\cite{MMZ} exhibit non-uniqueness with charge concentration. On the
circle with zero self-force, Hauray \cite[Theorems~1.7--1.9, Corollary~1.11]{Hau}
gives existence for probability data of finite first velocity moment,
$W_1$ stability for bounded reference density and a particle limit
under his condition (1.9).

In three dimensions Lazarovici and Pickl \cite[Theorem~4.4]{LaP} and
Feistl-Held and Pickl \cite[Theorem~2.1]{FP} treat polynomial cut-offs
for random samples from phase-space densities under their respective
regularity and density hypotheses. For repulsive Coulomb forces in
$\R^3$, Serfaty and Duerinckx \cite[Appendix~A, Theorem~2]{Ser} obtain
a monokinetic limit for bounded density and uniformly $W^{1,\infty}$
velocity given initial weak spatial convergence and vanishing normalised
modulated energy. Myers, Colella and Van Straalen \cite{MCV} study
convergence after crossing numerically in one and two dimensions with
initial velocity dispersion and particle remapping.

\subsection*{Proof strategy}
We follow a moving area to bound the volume before crossing. Counting
encounters with transverse slices in time then controls the force
both on the sheet and in the lattice comparison.
For weak uniqueness we integrate the signed force derivative before
taking absolute values. For genericity we amplify a short wave and
control perturbations by cancellation between neighbouring slices.

\subsection*{Formal verification}
Theorems~A and~B are formally verified in Lean~4 with Mathlib, together
with the existence of the Green function and the finiteness of the first
crossing time. The formal statements follow Section~\ref{sec:results} on
the unit torus with Euclidean lifts and carry no further hypotheses. The
Lean project, with build instructions and a table matching each result to
its Lean declaration, is at \leanrepo. In two places the formal proof takes
a different route. For uniqueness among weak solutions it uses a
second-moment comparison in place of the signed maximal estimate of
Section~\ref{sec:weak}. For openness it uses a weaker bound on the force
at one scale, which suffices after integrating twice in time.

\newpage
\section{Setting and results}\label{sec:results}

Write $\T^3=\R^3/\Z^3$, with unit volume $dq$ and the quotient distance.
Use $|x|$ for distance to zero or the Euclidean norm in a chosen lift.
The mean-zero Green function and the force kernel satisfy
\[
 \Delta\Gamma=\delta_0-1,\qquad K=-\nabla\Gamma,\qquad
 K(z)=K_0(z)+K_1(z),\qquad K_0(z)=-\frac{z}{4\pi|z|^3}
\]
near zero, with $K_1$ smooth there. The formula for $K_0$ applies on all of
$\R^3\setminus\{0\}$. Thus $K$ is odd,
$\dive K=1-\delta_0$ and $|\nabla^jK(z)|\le C_j|z|^{-2-j}$ off zero.
For a probability measure $g$ on $\T^3\times\R^3$ let $\rho_g$ be
its spatial marginal and $E[g]=K*\rho_g$ wherever absolutely defined.
A weak solution on $[0,T]$ is a narrowly continuous curve of such
measures with $\int_0^T\int |v|\dd g_t\dd t<\infty$ satisfying
\begin{equation}\label{eq:vp}
 \partial_t g+v\cdot\nabla_xg+E[g_t]\cdot\nabla_vg=0
\end{equation}
in distributions. Require absolute convergence of $E[g_t]$ for
$\dd t\,\dd g_t$-almost every point and
\[
 \int(\partial_t\psi+v\cdot\nabla_x\psi+E[g_t]\cdot\nabla_v\psi)
       \dd g_t\dd t=0
\]
with integrable terms for each $\psi\in C_c^\infty((0,T)\times\T^3\times\R^3)$.

Let $\phi_0$ be smooth, of mean zero and nonconstant. Put
$u_0=\nabla\phi_0$ and $f_0=(\id,u_0)_\#dq$. We use lifts of sheets
$Y$ for which $Y(q,t)-q$ is periodic, taking the initial lift to be
the identity. Dots denote time derivatives. We write $D$ for $D_q$
on sheets and $D_x$ on fields. The cofactor matrix $\cof A=(\det A)A^{-T}$
extends by minors to singular matrices. Set
\begin{equation}\label{eq:sheet}
 F[Y](q,t)=\int K(Y(q,t)-Y(q',t))\dd q',\qquad
 \ddot X=F[X],\quad (X,\dot X)|_{t=0}=(\id,u_0).
\end{equation}
Let $A=DX$, $J=\det A$. The classical solution is smooth with $J>0$.
Write $\ts$ for the supremum of its times of existence. We prove below
that $\ts<\infty$ and $\min_q J(q,t)\to0$ as $t\uparrow\ts$.
Section~4.1 identifies this endpoint also for $C^1$ diffeomorphic
sheets with $C^1$ label velocity.

In decreasing order write the singular values of a matrix as
$\sigma_1,\sigma_2,\sigma_3$. Let $\G$ consist of the potentials just
specified for which there are $c_2,\epsilon_2>0$ such that
\begin{equation}\label{eq:rank}
 t<\ts,\quad J(q,t)\le\epsilon_2
 \quad\Longrightarrow\quad \sigma_2(A(q,t))\ge c_2 .
\end{equation}
In particular this is a condition before the crossing. Existence of
a limiting matrix there is part of the argument.

Fix a smooth radial probability density $\chi$ supported in the unit
ball of $\R^3$. Periodise $\chi_\e(z)=\e^{-3}\chi(z/\e)$ and set
$K_\e=K*\chi_\e$. Use a subscript $\e$ on $F$ and a superscript
$\e$ on $X$ for this replacement in \eqref{eq:sheet}. The softened
equation is globally smooth by the Lipschitz ordinary differential
equation in continuous periodic displacements, followed by differentiation
in labels. With $N=n^3$, $i\in\{0,\ldots,n-1\}^3$, set
\begin{equation}\label{eq:lattice}
 q_i=i/n,\qquad (x_i,\dot x_i)(0)=(q_i,u_0(q_i)),\qquad
 \ddot x_i=N^{-1}\sum_j K_\e(x_i-x_j).
\end{equation}
We use $W_1$ with cost the sum of spatial and velocity distances.

\newpage
\begin{theoremA}\label{thm:A}
For $\phi_0\in\G$ there are $T>\ts$ and positive constants
$\eta_0,\theta,c_0,c,C$ depending only on the datum and the fixed
mollifier with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The classical sheet extends to $[0,T]$ with $DX$ continuous
and uniformly H\"older in $q$, and $\dot X$ Lipschitz in $(q,t)$.
For each $q$ there is a null set $N_q\subset[0,T]$ such that for
$t\notin N_q$ the integral in \eqref{eq:sheet} converges absolutely
and $\ddot X(q,t)=F[X](q,t)$. The measure $f_t=(X,\dot X)(\cdot,t)_\#dq$
solves \eqref{eq:vp} weakly. For almost every $t$ its spatial
marginal is absolutely continuous.
\item Let $Y$ have initial data \eqref{eq:sheet} and be defined on
$[0,T']$, $T'\le T$.
Assume $DY$ is continuous with $\sup_t[DY(t)]_\beta<\infty$ for
some $\beta>0$, where $[\,\cdot\,]_\beta$ is the H\"older seminorm
in labels, and $\dot Y$ is Lipschitz in $(q,t)$. For each $q$ assume
that outside a null set of times the force integral converges absolutely
and $\ddot Y(q,t)=F[Y](q,t)$. Suppose also that
\begin{equation}\label{eq:osc}
 \limsup_{t\downarrow s}\|D\dot Y(t)-D\dot Y(s)\|_\infty
 \le\eta_0\qquad(\ts\le s<T').
\end{equation}
Then $Y=X$ on $[0,T']$. The sheet $X$ satisfies \eqref{eq:osc}.
Here the derivatives of Lipschitz functions are taken in $L^\infty$.
\item Every weak solution $g$ on $[0,T]$ with data $f_0$ and
$\rho_{g_t}\le M\rho_{f_t}$ as measures for almost every $t$, for
some finite $M$, equals $f$. The time $T$ is independent of $M$.
\item Uniformly on $[0,T]$ for all sufficiently small $\e$,
\[
 \|X^\e-X\|_\infty\le C\e^\theta,\qquad
 \|\dot X^\e-\dot X\|_\infty\le C\e^{\theta/2}.
\]
For \eqref{eq:lattice} with $\e=\exp(-c_0\sqrt{\log N})$,
\[
 \sup_{0\le t\le T} W_1\left(N^{-1}\sum_i\delta_{(x_i,\dot x_i)(t)},f_t\right)
 \le C\exp(-c\sqrt{\log N}).
\]
\end{enumerate}
\end{theoremA}

For a periodic function or an affine map plus a periodic function,
take differences in a lift. For $r=2^{-j}$, $j=0,1,\ldots$, define
\[
 m_r[g]=r^{-1}\sup_{|h|\le r}
 \|g(\cdot+h)+g(\cdot-h)-2g\|_\infty,\qquad [g]=\sum_r m_r[g].
\]
The seminorm ignores affine functions. On potentials of mean zero put
\begin{equation}\label{eq:norm}
 \|\phi\|_{\B}=\|\nabla\phi\|_\infty+[\nabla\phi].
\end{equation}
Section~12.1 identifies \eqref{eq:norm} with the $B^2_{\infty,1}$ norm
and proves the first inequality in
$\|\phi\|_{C^2}\le C\|\phi\|_{\B}\le C_\beta\|\phi\|_{C^{2,\beta}}$,
$0<\beta<1$. The second follows by summing $O(r^\beta)$.

\begin{theoremB}\label{thm:B}
The set $\G$ is open and dense among smooth potentials of mean zero
in the norm \eqref{eq:norm}. For every smooth nonconstant mean-zero
$\phi_0$ there is $k\in\{2\pi e_1,2\pi e_2,2\pi e_3\}$ depending only
on $\phi_0$ such that for each $0<\delta<1$ and all integers
$l\ge l_0(\phi_0,\delta)$, with an absolute $C$,
\[
 \phi_l(q)=\phi_0-\delta l^{-2}\cos(lk\cdot q)\in\G,\qquad
 \|\phi_l-\phi_0\|_{\B}\le C\delta .
\]
\end{theoremB}

Constants denoted by $C,c$ may change from line to line. The notation
$a\asymp b$ means $cb\le a\le Cb$ with uniform constants in the
parameters under discussion. All distances between labels are torus distances.
In small charts we use Euclidean lifts.

\section{How the estimates fit together}\label{sec:line}

\subsection{The volume and the normal}
Set $\tau=\ts-t$. For $\phi_0\in\G$ we shall prove
\begin{equation}\label{eq:inputs}
 J\ge c\tau,\qquad
 A,\dot A\ \text{extend in } C^\beta(\T^3)\ \text{to }\ts
 \quad(0<\beta<1).
\end{equation}
The tidal field contains $1/J$. To bound $J$ first, at a label with
$J(q,t)\le\epsilon_2$ choose a unit material area maximising its image
at $t$ and follow the volume divided by that moving area back to time
zero. The weighted divergence inequality gives the first bound in
\eqref{eq:inputs}.

This makes the density at worst of order $\tau^{-1}$. A logarithmic
elliptic estimate then bounds the tidal field by
$C\tau^{-1}(1+|\log\tau|)$. In the position equation there is a second
time integration, so $A$ stays bounded. To control $\dot A$ we must
remove the non-integrable part. Locally take labels $(p,y)$ with
$y\in\R^2$ in two well-conditioned directions. The image of $p$ fixed
is a graph. If $n$ is its normal, the distributional derivative of
the field of the graph contains a surface measure in the direction
$-n\otimes n$. On summing graphs the corresponding matrix is
$-J^{-1}n\otimes n$ at the observation label, apart from cut-offs.
For $e$ the $p$-direction and $N_e=(\cof A)e$,
\begin{equation}\label{eq:cancel}
 J^{-1}(n\otimes n)A=\frac{N_e\otimes e}{|N_e|^2}.
\end{equation}
Indeed $N_e^TA=Je^T$, so the volume factor has disappeared. The
remaining field can be estimated by the deviation of each
graph from its tangent plane. Section~\ref{sec:before} carries this out
at a scale determined by $[A]_\alpha$ itself.

\subsection{Counting intersections in time}
Write $\Xs=X(\ts)$, $\As=DX(\ts)$, $V=\dot X(\ts)$ and
$Z=\{q:\det\As(q)=0\}$. At each point of $Z$ the limiting derivative
has rank two and $\dot J\le-c$ by \eqref{eq:inputs}. A particle and
a nearby slice a distance $r$ away in the $p$ coordinate therefore
have relative normal speed comparable to $r$ when they meet. For
distant labels with a common image, Lemma~5.1 supplies the same
separation in normal velocity along the entire fibre.

Before $\ts$ one can count the slices within distance $a$ of a point
using the monotonicity of their heights in $p$. After $\ts$ this order
may be lost. Instead, for each $r$ we count the \emph{times} when a
particle is within $a$ of the slice. Their length is at most
$C\min(1,a/r)$. Thus for $I,Y$ as in Section~5.2 and $0<a\le1/2$,
\begin{equation}\label{eq:preview}
 \int_I\!\int\ind_{\{|Y(q,s)-Y(q',s)|<a\}}\dd q'\dd s
 \le Ca^2\int_0^1\min(1,a/r)\dd r=Ca^3\log(e/a).
\end{equation}
This proves absolute integrability of the force along a path. It also
explains the cost of the lattice comparison. A kernel of size
$(\e+|x|)^{-3}$ costs $C\log^2(e/\e)$ on summing dyadic annuli.
Exponentiating this loss is affordable at the softening in Theorem~A.

\subsection{One linear estimate for the sheet}
Write $Y_q=Y(q,s)$ temporarily. For a time weight $w$, the operator
\[
 U\longmapsto\int w(s)\int DK_\e(Y_q-Y_{q'})
                          (U_q-U_{q'})\dd q'\dd s
\]
occurs both on differentiating the softened force in labels and on
varying the sheet. In the first case $U=DY$, by integration by parts
in $q'$. In the second $U$ is the difference of two positions and $Y$
runs along their segment. At a crossing the jump term of this operator
has size $Cr^{\alpha-1}$ if $U$ is H\"older of exponent $\alpha$.
To compare observations $d$ apart, the change in the observation value
of $U$ alone costs
\[
 Cd^\alpha\int_d^1\frac{\dd r}{r}.
\]
Decrease $\alpha$ linearly from $a$ to $a/2$ over time $h$ and use
\[
 (t-s)d^{\alpha(s)}\log(e/d)\le C_a h d^{\alpha(t)}.
\]
The speed in the denominator also changes. To control this change we
estimate a time increment of the relative velocity while the two
positions are close. The same operator with a difference of two
position weights controls the required time increments of $U$.

\subsection{Comparison without a parametrised competitor}
For a weak solution the superposition principle gives random paths.
We couple them to the sheet by their initial labels. There is no
regularity in these labels on the competitor side. The replacement for
the H\"older estimate is a bound on the time integral of the linearised
field acting on $L^m$ functions of labels. At a spatial cut-off $R$ its
norm, even with a supremum over time intervals, is
\[
 C\frac{\log(1/R)}{m-1},\qquad 1<m\le2.
\]
The improvement over the absolute estimate in \eqref{eq:preview}
comes from a two-dimensional singular integral. Integrating the
Newtonian tidal field along a half-line produces a kernel of degree
$-2$ on a transverse plane with zero circular mean. We show that
bounded variation of the relative velocity suffices to retain this
cancellation along the actual paths.

Group paths by their maximal displacement from the reference.
Lemma~9.1 treats slices with $r$ larger than a constant times the sum
of the position and velocity errors by monotonicity. Below the spatial
cut-off we use density domination twice.
At resolution $\exp(-12L)$ we take $m=1+1/\log L$. This keeps the
cost of summing the groups bounded and gives growth at most
$CL\log L$ for the integrated velocity error. Passing successively
through scales $L,2L,4L,\ldots$ would then take infinite time.

\subsection{One norm for density and openness}
A wave of frequency $l$ and amplitude $\delta/l^2$ costs $O(\delta)$
in \eqref{eq:norm}. Its effect on the deformation to leading order is
a matrix of rank one, even when its effect on the density is large.
At least one of three coordinate waves is amplified without limit by
the background flow. We follow that wave until it causes a crossing
while the background is still invertible. For openness we must tolerate
the high frequencies allowed by the same norm. The decisive feature of
a centred second difference is that the two intervals of slice indices
across which the field jumps have equal length. Only the difference
of the jump coefficients remains.

\section{Regularity up to the crossing}\label{sec:before}

\subsection{The classical interval}
A local diffeomorphism with positive determinant here is a covering
of degree one, by the periodic lift. Thus while $J>0$ we can write
\[
 u\circ X=\dot X,\qquad \rho\circ X=J^{-1},\qquad
 \Delta\Phi=\rho-1,\qquad H=(\nabla^2\Phi)\circ X.
\]
The equations in space are
\[
 (\partial_t+u\cdot\nabla)u=-\nabla\Phi,\qquad
 (\partial_t+u\cdot\nabla)\rho=-\rho\,\dive u.
\]
We record the continuation estimates, including a version used later
for data with no rank assumption. For integers $k\ge2$ set
$U_k=\|u\|_{H^{k+1}}$, $P_k=\|\rho-1\|_{H^k}$. Then
\begin{equation}\label{eq:energy}
 \dot U_k\le C_k(\|\nabla u\|_\infty U_k+P_k),\qquad
 \dot P_k\le C_k(\|\nabla u\|_\infty P_k+\|\rho\|_\infty U_k).
\end{equation}
Indeed, integrate the principal transport term by parts. The remaining
products at top order distribute $k$ derivatives between two factors
$\nabla u,\nabla u$ or $\rho,\nabla u$. For $j$ derivatives on the
first factor use Gagliardo--Nirenberg in $L^{2k/j}$ with interpolation
parameter $j/k$ between $L^\infty$ and $H^k$, and the complementary
exponent on the other factor. Weighted arithmetic--geometric mean
gives \eqref{eq:energy}, including lower orders by the same argument.
The field gains one derivative by Fourier series. Fourier truncations
satisfy these estimates uniformly. By Sobolev embedding the derivative
of $1+U_2+P_2$ is bounded by a constant times its square. Higher norms
are then bounded on a common interval. Bounds on time derivatives one
order lower give compactness and a smooth diagonal limit. The
$L^2\times H^1$ difference estimate for $(\rho,u)$ gives uniqueness on
smooth intervals, and the characteristic formula preserves positivity.
This also proves continuation if the indicated norms stay bounded.

Along a label $S=\dot A A^{-1}=(\nabla u)\circ X$ stays symmetric,
since $\dot S=-S^2-H$ and $S(0)$ is symmetric. Thus with
$\vartheta=\tr S$ and $a=J^{1/3}$,
\begin{equation}\label{eq:trace}
 \dot\vartheta=1-J^{-1}-|S|_{\rm HS}^2,\qquad
 \vartheta=(\log J)^{\displaystyle\cdot},\qquad
 \ddot a\le (a-a^{-2})/3.
\end{equation}
Here $|\cdot|_{\rm HS}$ is the Hilbert--Schmidt norm.
At a minimum of $\Delta\phi_0$ the initial derivative of $a$ is
negative, and $a$ stays concave while $a\le1$. Hence
$\ts\le3/|\min\Delta\phi_0|$. Comparing $\ddot a\le a/3$ forwards
with the solution having the same value and derivative gives
\begin{equation}\label{eq:theta}
 \vartheta\ge-\sqrt3\coth(\tau/\sqrt3)\ge-3/\tau-C .
\end{equation}
Indeed the upper comparison
$a(t)\cosh(h/\sqrt3)+\sqrt3\dot a(t)\sinh(h/\sqrt3)$
must be positive for $0<h<\tau$. Backwards comparison to time zero
gives $\vartheta\le\sqrt3\coth(t/\sqrt3)$. Consequently
$J/\sinh^3(t/\sqrt3)$ decreases along each label.

\begin{lemma}\label{lem:power}
If $\|\rho\|_\infty\le C\tau^{-\gamma}$ with $1\le\gamma<2$, then
\[
 \|H\|_\infty\le C\tau^{-\gamma}(1+\log(1+1/\tau)),
\]
and $A$ is bounded and converges uniformly as $t\uparrow\ts$.
Independently of the assumed density bound, for every smooth
nonconstant potential $\min J(\cdot,t)\to0$.
\end{lemma}
\begin{proof}
Put $\omega=C_1\tau^{-\gamma/2}\ge1$ with
$\omega^2\ge\|\rho\|_\infty$, $Y=\log(e+\omega U_2+P_2)$.
By \eqref{eq:energy},
$\dot Y\le C(\tau^{-1}+\|\nabla u\|_\infty+\omega)$.
The principal value kernel for the Hessian has zero spherical mean
and there is also a local multiple of the density. Subtract the central
value within radius $c(e+P_2)^{-2}$ and use $H^2\subset C^{1/2}$.
Outside that radius integrate $C|z|^{-3}$ directly. This gives
$\|H\|_\infty\le C\tau^{-\gamma}(1+Y)$.
The largest positive eigenvalue of $S$ is at most
$C+\int_0^t\|H(s)\|_\infty\dd s$ since $\dot S\le-H$ in quadratic
forms. Its smallest eigenvalue is at least the trace minus twice this
bound. Using \eqref{eq:theta} and interchanging the time integrations,
\[
 Y(t)\le C(1+\log(1+1/\tau))
   +C\int_0^t(\ts-s)^{1-\gamma}(1+Y(s))\dd s .
\]
The weight is integrable, so Gronwall gives the asserted estimate.
Now $\ddot A=-HA$ and $\int_0^\ts \tau\|H\|_\infty\dd t<\infty$
give a uniform bound on $A$ by the same double integration and
Gronwall. Then $\|\dot A\|_\infty$ is integrable, giving convergence.

If $J$ were bounded below, this argument with $\gamma=1$ would give
bounded $A^{-1}$ and
\[
 \int_0^\ts\|\nabla u\|_\infty\dd t\le
 \sup_{t<\ts}\|A^{-1}\|_\infty\int_0^\ts\|\dot A\|_\infty\dd t<\infty.
\]
Thus \eqref{eq:energy} would continue the solution with positive determinant.
There is therefore a sequence with $\min J\to0$, and the monotonicity
after \eqref{eq:theta} gives the full limit.
\end{proof}

For two diffeomorphic sheets with densities bounded by $B$, put
$d=\|X-Y\|_\infty$ in lifts. For small $d$,
\begin{equation}\label{eq:osgood}
 \|F[X]-F[Y]\|_\infty\le CBd\log(e/d).
\end{equation}
Where the first separation is below $4d$, integrate both kernels
separately in balls of radii $4d,6d$. Elsewhere use the derivative
bound on the segment. The integral of $1/(d\log(e/d))$ diverges at
zero, so time integration gives uniqueness by Osgood's inequality
on each common compact interval. This and the limit of $\min J$ prove
the assertion about $C^1$ diffeomorphisms in Section~\ref{sec:results}.

\subsection{A material area}
From here through Section~10 assume $\phi_0\in\G$.
Fix $t<\ts$ with $J(q,t)\le\epsilon_2$. At this time choose a unit
vector $e$ maximising $|(\cof A)e|=\sigma_1\sigma_2\ge c_2^2$.
Keep it fixed on $[0,t]$ and put
\[
 N_e=(\cof A)e,\quad b=|N_e|,\quad n=N_e/b,\quad w=J/b.
\]
Since $\cof A=JA^{-T}$, $\dot N_e=(\vartheta I-S)N_e$ and
$(\log w)^{\displaystyle\cdot}=n\cdot Sn=:s_n$.
By \eqref{eq:trace}, $\dot\vartheta\le1-s_n^2$. The following
calculation also works starting at any $t_0<t$. Put
$h=\ts-t_0$, $L=\log(h/\tau)$ and $P=-\log(w(t)/w(t_0))$.
Multiplication by $\ts-s$ and integration by parts give
\begin{align}
 \frac{P^2}{L}
 &\le\int_{t_0}^t(\ts-s)s_n(s)^2\dd s \notag\\
 &\le h^2/2+h\vartheta(t_0)-\tau\vartheta(t)
       +P-\log\frac{b(t)}{b(t_0)} .\label{eq:area}
\end{align}
The first step is Cauchy--Schwarz. Whenever the last line is bounded
by $P+C$, the quadratic inequality gives $P\le L+C$ and hence
\begin{equation*}
 J(q,t)\ge e^{-C}J(q,t_0)\frac{b(t)}{b(t_0)}
                   \frac{\ts-t}{\ts-t_0}.
\end{equation*}
Only the final area needs a lower bound if $b(t_0)$ is bounded above.
At $t_0=0$, $b(0)=w(0)=1$, so \eqref{eq:theta} gives the required
upper bound and $J(q,t)\ge c\tau$. For $J>\epsilon_2$ this is
immediate. Lemma~\ref{lem:power} now gives $\|A\|_\infty\le C$,
and \eqref{eq:rank} gives $\sigma_2(A)\ge c$ everywhere, since
$J\le\|A\|\sigma_2^2$.

\subsection{Fields of individual layers}\label{sec:layers}
Here and below a layer is a graph $P(z)=(g(z),z)$, $z\in\R^2$,
carrying $\sigma(z)\dd z$. We give the estimates used on either
side of the crossing. At unit scale assume $\|\nabla g\|_\infty\le1/4$,
$[\nabla g]_\alpha\le C$, $0<\alpha<1$, and $\sigma$ supported
in a fixed disc with $\|\sigma\|_{C^\alpha}\le B$. Off the support let
$E(x)=\int K_0(x-P(z))\sigma(z)\dd z$ and let $d$ be the distance
to the support of the layer. Then
\begin{equation}\label{eq:layer}
 |E|\le CB,\quad |DE|\le CBd^{\alpha-1},\quad
 |D^2E|\le CBd^{\alpha-2}\qquad(d>0).
\end{equation}
Writing $\nu=(1,-\nabla g)$, the upper minus lower trace of $E$
is $-\sigma\nu/|\nu|^2$. Thus the singular part of $DE$ is
$-(n\otimes n)\sigma(z)\dd z$ on the graph, $n=\nu/|\nu|$.

Here are details. For height $t=|x_1-g(x')|>0$ and $u=|z-x'|$,
distance is comparable to $t+u$, also for the tangent plane at $x'$
and all intermediate graphs. In the integral for $DE$, replace
$\sigma$ on $u<1$ by $\sigma(x')$ and the graph by that plane.
The errors are bounded by
\[
 CB\int_0^1\left(\frac{u^\alpha}{(t+u)^3}
          +\frac{u^{1+\alpha}}{(t+u)^4}\right)u\dd u
 \le CBt^{\alpha-1}.
\]
The full plane integral of $DK_0$ vanishes. Entries with a tangential
derivative vanish by integration on expanding discs and the remaining
one by zero divergence off the origin. The tail costs $CB$. Integrate
the derivative bound from height one to obtain the field bound.
Two points on one side at distance $h\le1$ can be moved vertically
by $2h$ away from the graph and joined there. Integrating on the
three segments gives oscillation at most $CBh^\alpha$. The two traces
therefore exist. In their difference the errors from replacing the
graph and density by their tangent and central values on $u<\delta$
are $O(B\delta^\alpha)$ by the same comparison one derivative lower.
The exterior has equal traces. In the symmetric expanding-disc limit
the full plane of density $\sigma/|\nu|$ per area has field
$-\sgn(x_1-g(x'))\sigma n/(2|\nu|)$ on the normal through the
base point, by polar integration and oddness. Taking the trace
difference and then $\delta\downarrow0$ gives the claimed jump.
Integration by parts on the two sides gives the measure formula.

In a ball disjoint from the support, the one-sided H\"older bounds
combine, since the traces agree there (split a segment at its first
and last intersections). Each field component is harmonic there.
Interior derivative estimates on the ball of radius $d$ now give
\eqref{eq:layer} for $d\le1$, and kernel bounds suffice for $d>1$.
For a graph given only on a larger disc one may subtract its tangent
plane at the centre, cut off the remainder outside the support and
add the plane back. We take the initial slopes sufficiently small
for this extension. In a chart of radius $r$ with the stated bounds
after rescaling both spaces by $1/r$, the two derivative bounds in
\eqref{eq:layer} acquire a factor $r^{-\alpha}$. The field bound and
jump are unchanged.

\subsection{A cover at the scale of the deformation}
Fix a classical time and put $B=\|\rho\|_\infty\ge1$, $H_\alpha=[A]_\alpha$.
In the next three estimates the constants depend only on $\alpha$,
$\sup\|A\|$ and the lower bound for $\sigma_2$, apart from the indicated
$H_0$. In particular they are independent of $B,H_\alpha,r$. We claim
\begin{align}
 [DF[X]]_\alpha &\le CB(1+H_\alpha)\log(e+H_\alpha),\label{eq:holdforce}\\
 \|DF[X]\|_\infty &\le C_{H_0}(1+B^{1-\alpha})
                         \quad\text{if } H_\alpha\le H_0 .\label{eq:supforce}
\end{align}
Fix an enlargement factor $L_{\rm ch}\ge20$ large enough for the
transverse conditioning. Choose $r=c(1+H_\alpha)^{-1/\alpha}$ so that
$A$ has small oscillation on every ball of radius $L_{\rm ch}r$.
Use a smooth partition $\psi_i$ on balls of radius $r$ with
$r/2$-separated centres and $|D\psi_i|\le C/r$, obtained by
normalising translates of a bump. The enlarged balls have bounded
overlap. At each centre take the least right singular direction
as the $p$-axis and the corresponding left one as the $x_1$-axis.
In these coordinates $A$ is close to $\mathrm{diag}(a,B_i)$ with
$B_i$ a uniformly invertible two by two matrix. In particular, for
each fixed $p$, $y\mapsto X_\perp(p,y)$ is uniformly bi-Lipschitz
on the enlarged chart. Indeed its difference from $B_i y$ has
small Lipschitz constant, so the inverse also exists on a disc of
radius $cr$ around each projected support point by contraction.
The image of a slice is a graph of small slope, with density
$\psi_i/|\det D_yX_\perp|$ in projected coordinates. In rescaled
variables its density and slope have bounded $C^\alpha$ norms by
the inverse matrix formula and $r^\alpha H_\alpha\le C$.

Localise the sources to a ball of radius $2r$ about an observation
point $x_0$ with a smooth spatial cut-off equal to one on $B_r(x_0)$
and of gradient at most $C/r$. This preserves the rescaled bounds.
For $x\in B_{r/2}(x_0)$ let $\mu_x(s)$ be the sum over charts of
the lengths in $p$ of the nonempty layers at distance less than $s$
from $x$. For $0<s\le4r$ we have
\begin{equation}\label{eq:count}
 \mu_x(s)\le CBs,\qquad \mu_x(s)\le Cr^{-2}.
\end{equation}
In fact each such layer has a source point within $s$ of $x$.
The unweighted disc of label radius $s$ about that label in the same slice
maps inside $B_{Cs}(x)$ by the uniform bound on $A$. Integrating the
areas of these discs in $p$ and using bounded overlap of the enlarged
charts gives $cs^2\mu_x(s)\le C\int_{B_{Cs}(x)}\rho\le CBs^3$.
The other bound counts $O(r^{-3})$ charts of thickness $2r$.
All contributing layers are within $3r$, so both bounds extend to
larger $s$.

Let $L(x)$ denote the sum of the ordinary, off-graph derivatives
of the layers, integrated in $p$. By \eqref{eq:layer} and
\eqref{eq:count},
\[
 |L(x)|\le Cr^{-\alpha}\int_0^{3r}s^{\alpha-1}\dd\mu_x(s)
 \le CB .
\]
For $|x-x'|=h<r/4$, layers within $2h$ of $x$ are within $3h$
of $x'$, hence cost $CBr^{-\alpha}h^\alpha$ in the difference.
On the rest integrate $Cr^{-\alpha}hs^{\alpha-2}$ against
$\dd\mu_x(s)$ from $2h$ upwards, giving the same bound.
These integrations follow by summing geometric series on dyadic
shells. In particular the regular part is continuous. The distributional
jump formula integrated in $p$ is legitimate by these absolute bounds
and finite layer mass. As $X$ is a diffeomorphism, its singular
term becomes $-\sum_i(\psi_i/J)n_i\otimes n_i$ at $X(q)$ in the
inner ball, where $n_i$ is the image normal to the slice through $q$.
Both sides are continuous there, so the identity holds pointwise.

The smooth periodic correction costs $C$ with one more derivative.
For the sources outside the cut-off the derivative of the field
costs $CB\log(e/r)$ and its next derivative $CB/r$ by direct
integration. Write $L_0$ for these two contributions together with
$L$. Multiplying by $A$ and using \eqref{eq:cancel} gives
\[
 DF[X](q)=L_0(X(q))A(q)
   -\sum_i\psi_i(q)\frac{((\cof A(q))e_{1,i})\otimes e_{1,i}}
                              {|(\cof A(q))e_{1,i}|^2},
\]
where $e_{1,i}$ is the chart's $p$-axis. The denominators are bounded
below on enlarged charts by the two transverse singular values and
small oscillation. The sum has seminorm at most $Cr^{-\alpha}$
by bounded overlap. Comparing labels at distance less than $cr$
in this formula, and using the sup bound $CB\log(e/r)$ at larger
distances, proves \eqref{eq:holdforce}. If $H_\alpha\le H_0$ we
can fix $r$ independent of time. The exterior costs $C_r$ by total
mass. Splitting the integral for $L$ at $s=r^{-2}/B$, using both
bounds in \eqref{eq:count}, gives $C_r B^{1-\alpha}$. This proves
\eqref{eq:supforce}.

Finally $A(t)=I+tDu_0+\int_0^t(t-s)DF[X](s)\dd s$ and
$(t-s)B(s)\le C$. Thus
\[
 H_\alpha(t)\le C+C\int_0^t(1+H_\alpha)\log(e+H_\alpha)\dd s .
\]
Taking the double logarithm of $e$ plus the right side bounds
$H_\alpha$ uniformly. Given $0<\beta<1$, first close this bound for
$\beta<\alpha<1$. Interpolating \eqref{eq:holdforce} and \eqref{eq:supforce},
\[
 [DF[X]]_\beta\le C\|DF[X]\|_\infty^{1-\beta/\alpha}
                    [DF[X]]_\alpha^{\beta/\alpha}
 \le C(1+B^{1-\alpha+\beta}).
\]
Since $B\le C/\tau$ the last power is integrable in time. The mean
force is zero by oddness. Integration proves
\eqref{eq:inputs} and convergence of $X,\dot X$ in $C^{1,\beta}$.
By \eqref{eq:rank}, $\As$ has rank two on the nonempty compact set $Z$.

\section{Geometry of the crossing}\label{sec:geom}

\subsection{Labels with a common image}
Near $Z$ let $v,\nu$ be least right and left unit singular vectors
of $\As$, with signs paired by the leading term of the cofactor.
The least singular value is simple there, so the directions are
continuous locally. On $Z$,
\begin{equation}\label{eq:normal}
 \cof\As=\sigma_1\sigma_2\,\nu\otimes v,\qquad
 \nu\cdot DVv=\dot J(\ts)/(\sigma_1\sigma_2)\le-b_0<0.
\end{equation}
The last inequality follows by taking a left difference quotient
in $J\ge c\tau$.

\begin{lemma}\label{lem:fibre}
If $\Xs(q)=\Xs(q')$ with $q\ne q'$, both labels lie in $Z$,
their image normals agree up to sign and
\[
 |\nu(q')\cdot(V(q)-V(q'))|\ge b_0|q-q'|.
\]
\end{lemma}
\begin{proof}
The fibre is connected. Otherwise separate its two compact parts by
disjoint open sets. For a sufficiently small ball about the image
point and $t$ sufficiently close to $\ts$, the inverse image under
$X(t)$ lies in their union and meets both, contradicting connectedness.
No point of this nontrivial fibre is isolated, so all are singular.
In a small product neighbourhood with axes $v,\nu$, the implicit
function theorem gives a unique graph $y=y(p)$ solving
$X_{*,\perp}(p,y)=x_\perp$. Along it the derivative of $X_{*,1}$
is $\det\As/\det D_yX_{*,\perp}$, of fixed weak sign. Its level set
is an interval. A singleton would isolate the point. Thus this
nontrivial fibre is a compact connected one-dimensional $C^1$
manifold with possible boundary.

The images of small disjoint transverse label discs at two points of
the fibre cannot meet transversely. Such an intersection would persist
under the $C^1$ approximation by $X(t)$, contradicting injectivity.
Thus their normals are parallel. Orient this arc or circle and take
its continuous unit tangent as $v$. Then $(\cof\As)v/|(\cof\As)v|$
is continuous and lies in a fixed antipodal pair, so is constant. By
\eqref{eq:normal} the velocity component along it decreases at rate
at least $b_0$. This excludes a circle and proves the inequality
by integration on the arc.
\end{proof}

Consequently, given $a,\mu>0$, there is $\kappa(a,\mu)>0$ such that
$|q-q'|\ge a$ and $|\Xs(q)-\Xs(q')|\le\kappa(a,\mu)$ imply that
both normals are defined,
\begin{align}
 |\nu(q')\cdot(V(q)-V(q'))|&\ge (b_0/2)|q-q'|,\notag\\
 \sigma_3(\As(q))+\sigma_3(\As(q'))+
          \min_\pm|\nu(q)\pm\nu(q')|&\le\mu .\label{eq:separated}
\end{align}
Otherwise compactness would contradict Lemma~\ref{lem:fibre}.

\subsection{A common class of maps}
Fix a small tolerance $\eta>0$, the enlargement factor $L_{\rm ch}$
as in Section~4.4 and then a small radius $r_0>0$.
Use finitely many charts centred on $Z$ with axes as in
\eqref{eq:normal}. Write $q=(p,y)$, $x=(x_1,x_\perp)$ in each.
We use cylinders $|p|,|y|<r_0$ with a smooth partition
$1=\psi_0+\sum_i\psi_i$, where $\psi_i$ is supported in the
$i$th cylinder and $\supp\psi_0$ misses $Z$. The half-size cylinders
cover $Z$. On cylinders enlarged by $L_{\rm ch}$ the oscillations
of $\As,DV$ and the normal direction are at most $\eta$. At the centre
$\As=\mathrm{diag}(0,B_i)$ with $\det B_i>0$ in oriented frames,
and $\partial_pV_1=-b_i\le-b_0$. All $B_i,B_i^{-1}$ are uniformly
bounded.
Let $U$ be the union of the half-size cylinders. Choose $0<\mu\le\eta$
below the minimum of $\sigma_3(\As)$ off $U$ if the complement is
nonempty. Fix $\kappa\le\kappa(r_0/2,\mu)$ with $C\kappa<r_0/4$ for
the transverse inversion constant below. Require $C(h+\e)\ll\kappa$.

Take $h>0$ small, $t_1=\ts-h/2$, $I=[t_1,\ts+h/2]$. We work on
$I$ or an initial subinterval, with continuous $DY$ and Lipschitz
$\dot Y$. For a non-increasing exponent $0<a_-\le\alpha(s)\le a_+<1/2$
impose the convex bounds
\begin{equation}\label{eq:class}
\begin{aligned}
 \|Y-\Xs\|_{C^1}&\le C_0h,&
 \|D\dot Y-DV\|_\infty&\le\eta,\\
 \|DY(t_1)-DX(t_1)\|_\infty&\le c_*h,&
 [DY(s)]_{\alpha(s)}&\le B_*,\qquad \Lip_t\dot Y\le B_F .
\end{aligned}
\end{equation}
Here $C_0=8(1+\sup_{t\le\ts}\|\dot X(t)\|_{C^1})$,
$c_*$ is small enough to give $\det DY(t_1)\ge ch$ by
\eqref{eq:inputs}, and $B_*,B_F$ are fixed bounds to be chosen.
Constants may depend on the charts, exponents and fixed bounds,
uniformly in $h,\e$. The geometric conclusions below only require
first three inequalities, even with the velocity tolerance relaxed
from $\eta$ to $2\eta$.
We take $\eta$ small in terms of the uniform matrix and velocity
bounds and $b_0$, then $r_0$, then $h$, then $\e$.
For $q'\in\supp\psi_0$ and any $q$,
\begin{equation}\label{eq:regular}
 |Y(q,s)-Y(q',s)|\ge c|q-q'|.
\end{equation}
Indeed this holds at $\Xs$ by local invertibility, compactness and
Lemma~\ref{lem:fibre}, and persists by $C^1$ closeness.

\subsection{Heights of moving slices}
Consider a source slice $(p',u)$ in chart $i$ and an observation
label $q$. For a shift $|z|\le\e$ define its foot $u^{\rm foot}_z(s)$ and height
$\delta_z(s)$ by
\begin{equation}\label{eq:foot}
 Y(q,s)-z-Y(p',u^{\rm foot}_z(s),s)=\delta_z(s)e_1
\end{equation}
in image coordinates. Whenever the foot is used below,
\[
 |Y(q,s)-z-Y(p',u,s)|\asymp|\delta_z(s)|+|u-u^{\rm foot}_z(s)|
\]
on the source support by transverse invertibility and small slope.

If $q$ is in the triple cylinder, put $r=|p-p'|$. For $r\ge K_*\e$
with $K_*$ sufficiently large (all $r>0$ when $z=0$), the foot
exists uniquely in the enlarged chart. In fact
$D_yY_\perp=B_i+O(\eta)$, $\partial_pY_\perp,D_yY_1=O(\eta)$,
so inversion gives $|u^{\rm foot}_z-y|\le C(\eta r+|z|)\le C'\eta r$.
Differentiating \eqref{eq:foot} and using
$\dot Y(q)-\dot Y(q')=DV(\widehat q_i)(q-q')+O(\eta|q-q'|)$,
where $\widehat q_i$ is the centre, gives
\begin{equation}\label{eq:rate}
 |\dot u^{\rm foot}_z|\le Cr,\qquad
 \dot\delta_z=-b_i(p-p')+O(\eta r),\qquad
 |\delta_z-\delta_0|\le C\e .
\end{equation}
At $t_1$ the unshifted height has the sign of $p-p'$ and modulus
at least $chr$, since at fixed projected position the derivative in
$p$ equals $\det DY/\det D_yY_\perp$.

If $q$ is outside the double cylinder, the source slice either stays
a fixed distance from $Y(q,s)$ or has a foot throughout $I$ with
\begin{equation}\label{eq:far}
 |\dot u^{\rm foot}_z|\le C,\qquad c\le|\dot\delta_z|\le C .
\end{equation}
If the distance ever falls below $\kappa/4$, transverse inversion
and the $O(h+\e)$ motion relative to $\Xs$ give a foot within
$C\kappa$ of the source label's transverse coordinate at all times.
The two labels are separated by at least $r_0/2$ and their limiting
images by at most $\kappa$, decreasing $h,\e$ if needed.
For $q'_z=(p',u^{\rm foot}_z)$ the normal velocity difference at the foot is
at least $(b_0/2-C\eta)|q-q'_z|$ in modulus by
\eqref{eq:separated} and \eqref{eq:class}. The correction from moving
the foot is at most $C\eta|q-q'_z|$, by the transverse equation.
This proves \eqref{eq:far}, with constant sign by continuity.
The same alternatives hold with threshold $\kappa/2$. Indeed the
correction in the normal coordinate due to transverse inversion
is $O(\eta\kappa)$ and the time and shift errors are $O(h+\e)$.

Call the small-distance case a distant meeting, even if the height
has no zero in $I$. Two sufficiently close observations use a common
description. Choose the local one if the first lies in the cylinder of
factor $5/2$. Otherwise test the first at $\kappa/4$. In the meeting
case use the $\kappa/2$ test for its neighbour, and in the separated
case retain distance $\kappa/8$ for both. For distant meetings put
$r=1$, with constants allowed to depend on $r_0$. In both cases let
$S_z$ be the zero of the height, continuing it linearly with endpoint
slope outside the time interval when necessary. Then
\begin{equation}\label{eq:cross}
 |\delta_z(s)|\asymp r|s-S_z|.
\end{equation}
Only zeros in the actual time interval give intersection terms.

\section{The time integral of the linearised force}\label{sec:linear}

For $Y$ satisfying \eqref{eq:class}, $t\in I$, $\e>0$ and a time
weight $w$ on $[t_1,t]$, set
\begin{equation}\label{eq:operator}
 \V_Y[U](q)=\int_{t_1}^t w(s)\int DK_\e(Y(q,s)-Y(q',s))
                 (U(q,s)-U(q',s))\dd q'\dd s .
\end{equation}
The operator acts column by column. We suppress $w,\e,t$ in its
notation. Integration of a periodic derivative in $q'$ gives the
first identity below. The second is the fundamental theorem of calculus
for $Y_\lambda=Y^0+\lambda\Delta$, $\Delta=Y^1-Y^0$.
\begin{equation}\label{eq:two}
\begin{aligned}
 D\int w F_\e[Y]\dd s&=\V_Y[DY],\\
 \int w(F_\e[Y^1]-F_\e[Y^0])\dd s&=
                 \int_0^1\V_{Y_\lambda}[\Delta]\dd\lambda .
\end{aligned}
\end{equation}
Let $U$ be continuous on $\T^3\times[t_1,t]$ with $[U(s)]_{\alpha(s)}\le B$.
For a bounded representative of $w$ write $W=\sup_s|w(s)|$,
$P(r)=\sup_s|w(s)|r^{\alpha(s)}$ and $\Lambda(r)=P(r)\log(e/r)$,
$0<r\le1$, with both suprema over $[t_1,t]$.

\subsection{The contribution of a slice}
With $q$ fixed, the layer in a chart has label density
\[
 m(u,s)=\psi_i(p',u)(U(q,s)-U(p',u,s)).
\]
It suffices to take $U$ vector valued. To specify the contraction,
let $E_{m_j}(x,s)=\int K(x-Y(p',u,s))m_j(u,s)\dd u$ for each
component $m_j$ and write
$\mathcal T_m=\sum_{j=1}^3\partial_{x_j}E_{m_j}$.
Whereas $\sigma$ in Section~4.3 is per unit projected area,
$\widetilde m=m/g$ is per unit surface area, with
$g=|\partial_{u_1}Y\times\partial_{u_2}Y|$. Denote the unit normal
by $n$. For a local slice with $r\ge K_*\e$ or a distant meeting,
its contribution to \eqref{eq:operator} is the average against
$\chi_\e(z)\dd z$ of
\begin{equation}\label{eq:jump}
 \int_{t_1}^t w(s)(\mathcal T_m)_{\rm reg}(Y(q,s)-z,s)\dd s
 -\ind_{\{S_z\in[t_1,t]\}}
       \left.\frac{w(n\otimes n)\widetilde m}{|v|}\right|_{S_z}.
\end{equation}
Here $v=n\cdot(\dot Y(q)-\dot Y(p',u^{\rm foot}_z))=(n\cdot e_1)\dot\delta_z$
is the relative normal velocity. To see the formula, convolve the distributional identity of
Section~\ref{sec:layers} in space first. On the surface part the map
$(s,u)\mapsto z=Y(q,s)-Y(p',u,s)$ has absolute Jacobian $g|v|$,
with $|v|\asymp r$ at an intersection. Its multiplicity for
$|z|\le\e$ is at most one by \eqref{eq:cross}. This proves the
formula by change of variables, endpoints being null in $z$.

The slice costs at most $CBP(r)/r$. In fact
$|m(u^{\rm foot}_z,s)|\le CBr^{\alpha(s)}$ and the transverse H\"older norm
is at most $CB$. The ordinary derivative costs
$CB|\delta_z|^{\alpha(s)-1}$ by \eqref{eq:layer}, and
$\int |w||\delta_z|^{\alpha(s)-1}\dd s\le CP(r)/r$
by \eqref{eq:cross} and $a_->0$. For the density
$\psi_i(p',u)b(s)$ with $|b(s)|\le Bd^{\alpha(s)}$ the same
argument gives $CBP(d)/r$, using $r^{\alpha(s)}\le1$.
On local slices $r\le C_1\e$, for any fixed $C_1$, direct integration
instead gives bounds
\begin{equation}\label{eq:small}
 CB\e^{\alpha(s)-1},\qquad CB\e^{\alpha(s)-2}
\end{equation}
for the softened derivative and its next spatial derivative.
Indeed $|D^j K_\e(x)|\le C_j(\e+|x|)^{-2-j}$ by scaling near
zero and differentiation elsewhere. Here
$\e+|Y(q)-Y(p',u)|\ge c(\e+|u-y|)$, so integrate against
$CB(\e+|u-y|)^{\alpha(s)}\dd u$. With density $\psi_i$ alone
the bounds are $C/\e,C/\e^2$.

\begin{lemma}\label{lem:size}
For bounded measurable $w$,
\[
 \|\V_Y[U]\|_\infty\le CBW,\qquad
 \|\V_Y[DY]\|_\infty\le W\,o(1)\quad(h+\e\to0).
\]
The second bound is uniform with the constants of \eqref{eq:class}
fixed.
\end{lemma}
\begin{proof}
Sum the slice bounds using $\int_0^1r^{a_--1}\dd r<\infty$.
The regular sources in \eqref{eq:regular} cost at most
$CBW\int|q-q'|^{a_--3}\dd q'$, and separated sources are smooth.
For the second claim local slices $r\le r_c$ cost
$CW(r_c^{a_-}+\e^{a_-})$. At $r\ge r_c$ and at distant meetings
the ordinary parts cost $C_{r_c}Wh^{a_-}$ by \eqref{eq:cross}.
Regular and separated sources cost $CWh$.

For the remaining jumps the foot label $q'$ is separated from $q$ by
a positive distance depending on $r_c,r_0$, and
$|\Xs(q)-\Xs(q')|\le Ch+\e$. Let $\omega_{r_c}(\delta)$ be the supremum
of $|n^T(DY(q)-DY(q'))|$ at such jumps with $h+\e\le\delta$, zero
for an empty set. Along any sequence with $h+\e\to0$ a subsequence
of the pairs converges to a common fibre. Every limiting normal is
orthogonal to the range of $\As(q')$ by independence of the transverse
columns, hence also to the range of $\As(q)$ by Lemma~\ref{lem:fibre}.
Thus $\omega_{r_c}(\delta)\to0$. The denominator in \eqref{eq:jump}
is bounded below for fixed $r_c$, so the remaining contribution is
at most $C_{r_c}W\omega_{r_c}(Ch+\e)$. Choose $r_c$ small first,
then $h,\e$.
\end{proof}

Two consequences will be useful. First, the force itself is uniformly
bounded for every positive softening by \eqref{eq:layer} summed over
the slices and by \eqref{eq:regular}. The bound does not use $B_F$.
For zero softening we use the same statement almost everywhere in
time for each $q$. To prove \eqref{eq:preview}, a local slice within
distance $a$ requires $|\delta_0|\le Ca$ and $|u-u^{\rm foot}_0(s)|\le Ca$.
Its integrated mass is at most $Ca^2\min(1,a/r)$ by \eqref{eq:rate}.
Integrate in $p'$. Distant meetings contribute $O(a^3)$ by
\eqref{eq:far}, regular sources $O(a^3)$ by \eqref{eq:regular},
and separated sources vanish for small $a$. Dyadic summation gives
absolute spacetime integrability of $|Y(q)-Y(q')|^{-2}$. Hence the force
computed by slices agrees with \eqref{eq:sheet} almost everywhere.
We write $F_0=F$ in comparisons of softenings.

Second, for $0\le\e'\le\e$ and $0\le\sigma\le a_+$,
\begin{equation}\label{eq:cons}
 \left\|\int w(F_\e[Y]-F_{\e'}[Y])\dd s\right\|_{C^\sigma}
             \le CW\e^{1/2}.
\end{equation}
Compare each force with $F$. Slices $r\le 2K_*\e$ cost $CW\e$
in total. Elsewhere a shift costs $C$ when $|\delta_0|\le C\e$,
and $C\e|\delta_0|^{a_--1}$ otherwise by the layer derivative
bound. The time integral is at most $C\e/r$. Regular sources give
$C\e\log(e/\e)$ by the split in \eqref{eq:osgood} and bounded
density. Thus the sup error is $CW\e\log(e/\e)$. By
\eqref{eq:two} and Lemma~\ref{lem:size} the time integrals are
$CW$-Lipschitz, also in the limit at zero. Interpolation proves
\eqref{eq:cons} since $a_+<1/2$.

\subsection{Relative acceleration}
For the rest of this section assume $Y$ is a convex combination of
at most two sheets $Y^j$ in \eqref{eq:class} satisfying
$\ddot Y^j=F_{\e_j}[Y^j]$, $0\le\e_j\le\e$. Suppose
\begin{equation}\label{eq:close}
 [Y^j(s)-Y(s)]_{\alpha(s)}\le b\le1
\end{equation}
for each $j$. A one-sheet application has $b=0$.

\begin{lemma}\label{lem:relative}
Fix $q$, $K_*\e\le r\le1$ and $0<D_0\le C_1r$. There is a
nonnegative function $G(s)$, independent of the choice of $q'$,
such that for every time interval $J_0\subset I$,
\[
 \int_{J_0}G(s)\dd s\le C(r|J_0|+D_0\log(e/r)).
\]
For each fixed $q'$ it bounds $|\ddot Y(q,s)-\ddot Y(q',s)|$ for
almost every $s$ with $|q-q'|\le C_1r$ and
$|Y^j(q,s)-Y^j(q',s)|\le D_0$ for each $j$. The majorant is common,
although the null set may depend on $q'$.
\end{lemma}
\begin{proof}
For $r$ bounded below use the uniform force bound. Otherwise split the
force of each $Y^j$ by its source charts. The regular part is
$CD_0$ by the $C^{a_-}$ bound for its density and the H\"older
estimate for the Newtonian Hessian. Indeed the regular cut-off is
supported on finitely many uniformly invertible patches, on each of
which the inverse and the reciprocal Jacobian have the required
bounds. Local slices of separation $r'\le C_2r$ contribute $Cr$
by the field bound, with $C_2$ fixed large. On other local slices
and distant meetings let $\delta$ be the height for $q$ at a fixed
shift of the $j$th kernel. A common bound for the difference is
\[
 C\left(\ind_{\{|\delta|\le C_3D_0\}}+
                       D_0|\delta|^{a_--1}\right).
\]
Outside the indicated set the segment stays at distance at least
$c|\delta|$ from the graph. This bound integrates to $CD_0/r'$
in time, with $r'=1$ for distant meetings. Separated slices
cost $CD_0$. Summing these majorants and averaging the shifts gives
$G$ as claimed.
\end{proof}

\subsection{The H\"older estimate}
For a function $U$ set $\Delta_{12}U=U(q_1)-U(q_2)$,
$d=|q_1-q_2|$. In addition to its spatial bound suppose
\begin{equation}\label{eq:mixed}
 |\Delta_{12}(U(s)-U(s'))|
 \le B'|s-s'|^{1/2}d^{\alpha(s)}\log(e/d)
       \qquad(t_1\le s'<s\le t)
\end{equation}
for all pairs.

\begin{proposition}\label{prop:lin}
Assume the hypotheses on $Y,Y^j,U$ in Sections~6.1--6.3, including
the equations for $Y^j$, \eqref{eq:close} and \eqref{eq:mixed}.
Let $w$ have Lipschitz constant at most one, $w(t)=0$, $W\le h$.
For $0<d\le\operatorname{diam}\T^3$ with $d^{1-\alpha(t)}\ge b$,
\begin{align}
 |\Delta_{12}\V_Y[U]|
 &\le CB\left(W^{1-a_+}d^{\alpha(t)}+\Lambda(d)\right)\notag\\
 &\quad+C(B+B')\int_{4d}^1\Lambda(r)(d/r)^{1/2}\frac{\dd r}{r}.
 \label{eq:mainlin}
\end{align}
An integral with lower limit greater than one is taken to be zero.
\end{proposition}
\begin{proof}
For $d$ bounded below use Lemma~\ref{lem:size}. Take $d$ small so
the two observations use the same charts. On regular sources within
$Cd$ of either label, integrate $CB|q_i-q'|^{\alpha(s)-3}$ directly.
On the complement the change of argument contributes
$CBd|q_1-q'|^{\alpha(s)-4}$ and the change of observation value
$CBd^{\alpha(s)}|q_1-q'|^{-3}$. These give $CB\Lambda(d)$ after
integration, as do separated sources.

In a local chart put $r=|p_1-p'|$ and
$r_d=\max(4d,2K_*\e)$. When $d\ge\e$, the slices $r\le r_d$
cost $CBP(d)$ for each observation separately by the slice estimates,
since $P(s)\le C(s/d)^{a_-}P(d)$ for $s\le Cd$. When $d<\e$,
\eqref{eq:small} gives per slice
$CB(d^{\alpha(s)}/\e+d\e^{\alpha(s)-2})$ for the change of
density and argument. Integrating over $O(\e)$ slices and in time
again gives $CBP(d)$ since $d\e^{\alpha(s)-1}\le d^{\alpha(s)}$.

Consider now $r>r_d$, or a distant meeting with $r=1$.
Fix $z$ and give the two heights, feet and zeros indices 1 and 2.
At equal times $|\delta_1-\delta_2|+|u_1-u_2|\le Cd$. The heights
have the same direction of monotonicity, by \eqref{eq:rate} or by
continuity along nearby observations in \eqref{eq:far}. Thus for
zeros in the interval
\begin{equation}\label{eq:zeros}
 |S_1-S_2|\le Cd/r,\qquad |u_1(S_1)-u_2(S_2)|\le Cd .
\end{equation}
If only one zero is inside, its distance from the relevant endpoint
is at most $Cd/r$ by the same argument.

The term $U(q_1,s)-U(q_2,s)$ costs $CBP(d)/r$ per slice by the
second density estimate after \eqref{eq:jump}. Hence use the same
$m=\psi_i(U(q_1,s)-U(p',u,s))$ for both observations from now on.
For the regular parts, where $|\delta_1|\le C_4d$ both heights are
$O(d)$ and each derivative costs $CB|\delta_i|^{\alpha(s)-1}$.
Elsewhere the difference costs $CBd|\delta_1|^{\alpha(s)-2}$.
Changing variables to height, the two integrals after weighting are
bounded by $CBP(d)/r$ times a constant bounded by
\[
 C\left(\int_0^{C_5}v^{a_--1}\dd v+
                  \int_1^\infty v^{a_+-2}\dd v\right).
\]
Here $v=|\delta_i|/d$, and the portion $1<v<C_5$ is bounded
separately. Summing $1/r$ gives the factor $\log(e/d)$.

It remains to compare the jumps. Write $\alpha_t=\alpha(t)$.
If just one zero precedes $t_1$ and the other contributes, then
$|\delta_1(t_1)|\le Cd$. Locally the initial lower bound on
$|\delta_{1,0}|$ implies $r\le C(d+\e)/h$. For $d<\e$ the shifts
satisfying this height condition have $\chi_\e$-measure at most
$Cd/\e$, since at fixed $z_\perp$ the height is affine in $z_1$
with slope $-1$. Hence the contribution is at most
\[
 CBW\min(1,d/\e)((d+\e)/h)^{\alpha_t}
       \le CBW^{1-a_+}d^{\alpha_t}.
\]
For a distant meeting, at fixed shift the initial height as a
function of $p'$ has derivative $-\det DY/\det D_yY_\perp$ of
modulus at least $ch$. The foot extends throughout the source
$p'$-interval once present near the support, since its $p'$-derivative
is $O(\eta)$. In a common lift this gives a single monotone initial
height on the whole interval, even if the contributing indices are
disconnected. Their length is at most $C\min(1,d/h)$, giving the same bound.

The weight difference, including a zero beyond $t$, costs at most
\[
 CB\int_0^1\min(W,d/r)r^{\alpha_t-1}\dd r
       \le CBW^{1-a_+}d^{\alpha_t}
\]
by splitting at $d/W$. A distant slice contributes the corresponding
bound at $r=1$ integrated over a bounded interval. For the remaining
differences use the common weight at $\bar S=\max(S_1,S_2)\le t$.
Changing the foot at the later time costs $CBP(d)/r$.
Changing the time in the density at fixed labels costs, by
\eqref{eq:mixed} and \eqref{eq:zeros},
$CB'\Lambda(r)(d/r)^{1/2}/r$. The area factor and normals change by
$C(d^{\alpha(\bar S)}+d/r)$, using the spatial bound at the later
time and $\Lip_t DY\le C$ from \eqref{eq:class}. For the spatial term
keep $|w(\bar S)|r^{\alpha(\bar S)}d^{\alpha(\bar S)}$ together.
Taking separate suprema could lose the power of $d$ at that time.
The two terms after integration cost at most
\[
 CBP(d)\int_0^1 r^{a_--1}\dd r+
 CB\int_{4d}^1 P(r)(d/r)\frac{\dd r}{r}.
\]

Finally the change of $v$ costs at most $CBP(r)|v_1-v_2|/r^2$.
Changing the normal costs the preceding normal estimate times $Cr$
in $v$, and changing the labels at a common time costs $Cd$.
For the remaining velocity increment fix the first pair
$q_1,q'_1=(p',u_1(S_1))$. Between the zeros, on an interval $J_z$
of length at most $Cd/r$, their separation under $Y$ is at most
$\e+Cd$, because they met up to $z$ at $S_1$ and their relative
velocity is $O(r)$. Under each $Y^j$ it is bounded by
\[
 D_0=C(\e+d+br^{\alpha_t})\le C(\e+d+r(d/r)^{1/2})\le Cr ,
\]
since $br^{\alpha_t}\le r(d/r)^{1-\alpha_t}\le\sqrt{rd}$.
For $d\ge\e$ use Lemma~\ref{lem:relative} on $J_z$ with
$D_0\le C\sqrt{rd}$. This costs $C\sqrt{rd}\log(e/r)$.
For $d<\e$ freeze $q'_1(z)$ at its intersection. Integrate the
relative acceleration for this fixed pair, applying the lemma
separately for each $z$. Set $J_z=\varnothing$ unless both zeros
contribute. If $s\in J_z$, then $|\delta_{1,z}(s)|\le Cd$,
a slab of length $O(d)$ in $z_1$ at fixed $z_\perp$. Also
$s\in E=\{|\delta_{1,0}|\le C\e\}$, an interval of length $O(\e/r)$.
With $\dd\mu_\e=\chi_\e(z)\dd z$, the averaged increment is at most
\begin{align*}
 \int\!\int_{J_z}G(s)\dd s\dd\mu_\e
 &=\int_E G(s)\,\mu_\e\{z:s\in J_z\}\dd s\\
 &\le C(d/\e)(\e+D_0\log(e/r))\le C\sqrt{rd}\log(e/r).
\end{align*}
This gives the integral in \eqref{eq:mainlin}. For $r$ bounded below,
including distant meetings, one may simply use $B_F|S_1-S_2|\le Cd$
for the time change. Terms evaluated at $r=1$ with a factor $d^{1/2}$
are absorbed by the integral over $[1/2,1]$.
\end{proof}

\section{Construction and uniqueness of the sheet}\label{sec:close}

\subsection{Starting before the crossing}
Fix $0<a<1/2$. On $[0,t_1]$, for fixed $h$, the classical
Jacobian has a positive lower bound. There exist $\theta_1>0$ and
$C_h$ such that
\begin{equation}\label{eq:early}
 \|X^\e-X\|_{C^{1,a}}+\|\dot X^\e-\dot X\|_{C^{1,a}}
          \le C_h\e^{\theta_1}
\end{equation}
there for small $\e$. To see this work while
$\|DX^\e-DX\|_\infty$ is below a fixed small threshold. All
intermediate maps are uniformly bi-Lipschitz with positive Jacobian.
For $M=1+[DX^\e]_{2a}$ their densities have $C^{2a}$ norm at most
$C_hM$. The periodic operator $\nabla^2\Delta^{-1}$ on mean-zero
functions is bounded on $C^{2a}$ and its output sup
norm here is at most $C_h\log(e+M)$ by subtraction in a ball of
radius $cM^{-1/(2a)}$ as in Lemma~\ref{lem:power}. The H\"older
bound follows directly by splitting the difference at distance $2d$
for points $d$ apart, subtracting the central value in the inner
balls and using $Cd|z|^{-4}$ on the exterior against $C_hM|z|^{2a}$
(the mean on concentric annuli is zero). Convolution preserves these
bounds. Thus $[DF_\e[X^\e]]_{2a}\le C_h M\log(e+M)$ and the
double logarithm argument bounds $M$ and $[D\dot X^\e]_{2a}$.

For an intermediate map $Y$ of density $\rho_Y$ the variation in
direction $U$ is
\[
 ((DK_\e*\rho_Y)\circ Y)U-
       (DK_\e*(\rho_Y\,U\circ Y^{-1}))\circ Y .
\]
Its $C^a$ norm is at most $C_h\|U\|_{C^a}$ by the same H\"older
estimate. On $X$ alone smoothing costs $C_h\e$ in sup norm with a
uniform $C^1$ bound, hence $C_h\e^{1-a}$ in $C^a$. Gronwall for
the difference and its velocity in $C^a$, followed by interpolation
with the uniform $C^{1,2a}$ bound, gives \eqref{eq:early}
with $\theta_1=a(1-a)/(1+a)$. It improves
the threshold for small $\e$, proving the estimate throughout.

\subsection{Two choices of weight}
Take $\alpha(s)=a-a(s-t_1)/(2h)$ and $a_+=a$, $a_-=a/2$.
For $w(s)=t-s$,
\[
 \Lambda(r)\le C_a h r^{\alpha(t)}
\]
by maximising $u\exp(-au\log(1/r)/(2h))\log(e/r)$ on $[0,h]$.
For $w(s)=t-s-(t'-s)_+$, $t_1\le t'<t$, we have instead
$\Lambda(r)\le(t-t')r^{\alpha(t)}\log(e/r)$.
Since $\alpha(t)\le a<1/2$,
\[
 \int_{4d}^1 r^{\alpha(t)}(d/r)^{1/2}\frac{\dd r}{r}
 \le\frac{d^{\alpha(t)}}{1/2-a}.
\]
For $d^{1-\alpha(t)}\ge b$, \eqref{eq:mainlin} therefore gives respectively
\begin{align}
 |\Delta_{12}\V_Y[U]|&\le C(B+B')h^{1-a}d^{\alpha(t)},\label{eq:w1}\\
 |\Delta_{12}\V_Y[U]|&\le C(B+B')h^{1/2-a}
    (t-t')^{1/2}d^{\alpha(t)}\log(e/d).\label{eq:w2}
\end{align}
In the second estimate use $(t-t')^{1-a}\le
h^{1/2-a}(t-t')^{1/2}$. These weights give the integral terms in
the position at $t$ and the position increment from $t'$ to $t$.

\subsection{Uniform estimates}
Take $a=1/4$ and fix
$B_*=4+4\sup_{s\le\ts}([DX(s)]_a+[D\dot X(s)]_a)$.
Of the two bounds $B_*,B_F$ only $B_*$ enters the layer estimate
for the force after Lemma~\ref{lem:size}. Take $B_F$ one larger than
that estimate. Fix $h$ small enough for the lemma and all absorptions
here and in Section~7.4, restricting $\e$ to a sufficiently small range.
Now use \eqref{eq:early} at $t_1=\ts-h/2$. For this $h$ take
$\e$ small enough that the initial $C^1$ errors are at most $h^2$ and
the spatial bounds in \eqref{eq:class} hold strictly. We show that
\eqref{eq:class} persists on $I$.
On any initial interval where the bounds hold, apply \eqref{eq:two}
with $U=DX^\e$, $B=B_*$, $b=0$. The least $B'$ in
\eqref{eq:mixed} is finite by smoothness. From \eqref{eq:w2} and
the free increment $(t-t')D\dot X^\e(t_1)$,
\[
 B'\le C+C(B_*+B')h^{1/2-a}.
\]
Thus $B'\le C$ independently of $\e,h$. Estimate \eqref{eq:w1}
gives
\[
 [DX^\e(t)]_{\alpha(t)}
 \le[DX^\e(t_1)]_a+h[D\dot X^\e(t_1)]_a+Ch^{1-a}<B_*.
\]
Lemma~\ref{lem:size} with $w=1$ gives
$\|D\dot X^\e(t)-D\dot X^\e(t_1)\|_\infty\le\eta/8$
by our choice of $h,\e$. The initial term differs from $DV$ by
at most $\eta/8$. Integrating these bounds and the force bound
gives $\|X^\e-\Xs\|_{C^1}<C_0h/2$. The strict improvements and
continuity give the assertion.

\subsection{Stability}
Let $Y^1=X^\e$, $Y^0=X^{\e'}$, $0<\e'\le\e$, and again
$\Delta=Y^1-Y^0$. Put
\[
 b=\sup_{s\in I}[\Delta(s)]_{\alpha(s)},\qquad
 E_{\rm in}=\e^{1/2}+[\Delta(t_1)]_a+[\dot\Delta(t_1)]_a .
\]
By \eqref{eq:class}, $b\le Ch$. Every intermediate $Y_\lambda$
satisfies \eqref{eq:close} with this $b$. For either weight write
\begin{equation}\label{eq:stab}
 \int w\ddot\Delta\dd s
  =\int_0^1\V_{Y_\lambda}[\Delta]\dd\lambda
          +\int w(F_\e-F_{\e'})[Y^0]\dd s .
\end{equation}
The last term costs $CW\e^{1/2}$ in $C^{\alpha(t)}$ by
\eqref{eq:cons}.

Use the least $B'$ in \eqref{eq:mixed} for $\Delta$, finite since
$\dot\Delta$ is Lipschitz in labels. For $d^{1-\alpha(t)}\ge b$,
\eqref{eq:w2} bounds the quotient defining $B'$ by
$CE_{\rm in}+C(b+B')h^{1/2-a}$. For smaller $d$ the numerator is bounded
both by $C(t-t')d$ and by $2b d^{\alpha(t)}$. Their geometric
mean is bounded by
\[
 C(t-t')^{1/2}d^{\alpha(t)}(b\,d^{1-\alpha(t)})^{1/2}
 \le Cb(t-t')^{1/2}d^{\alpha(t)}.
\]
Hence
$B'\le C(b+E_{\rm in})$. Now \eqref{eq:w1} gives on the first set of pairs
\[
 |\Delta_{12}\Delta(t)|\le(CE_{\rm in}+b/4)d^{\alpha(t)}
\]
for $h$ small. On the second set use a difference quotient of step
$b$ (unless $b=0$, when there is nothing to prove). The bounds
$[\Delta(t)]_{\alpha(t)}\le b$ and
$[D\Delta(t)]_{\alpha(t)}\le2B_*$ give
$\|D\Delta(t)\|_\infty\le C b^{\alpha(t)}$. Thus
$|\Delta_{12}\Delta(t)|\le Cb^{a/2}b d^{\alpha(t)}$ there.
Since $b\le Ch$, the factor $Cb^{a/2}$ can be absorbed. This proves
\begin{equation}\label{eq:stability}
 b\le CE_{\rm in} .
\end{equation}

\subsection{The limit}
By oddness the mean displacement difference is zero. Therefore
\eqref{eq:early} and \eqref{eq:stability} give a uniform Cauchy
bound $C\e^\theta$ for the positions, $\theta=\min(\theta_1,1/2)$.
Take forward or backward time differences of step $\e^{\theta/2}$
to stay in the interval. Bounded acceleration then gives an error
of $C\e^{\theta/2}$ for velocities.
Spatial interpolation gives uniform convergence of the deformation
gradients. The limit agrees with the classical solution on every
compact interval before $\ts$ by \eqref{eq:early} there. It inherits
\eqref{eq:class}, since a uniform Lipschitz bound on differences
passes to uniform limits.

For fixed $q$, on almost every slice and time the limiting observation
is off the source graph by \eqref{eq:cross}. The softened slice
fields then converge by ordinary integration, and the uniform layer
bound gives convergence in the time integral. For regular sources use
\eqref{eq:regular} and the integrable majorant $C|q-q'|^{-2}$.
The absolute integrability proved after Lemma~\ref{lem:size} gives
\eqref{eq:sheet} for every label and almost every time. Moreover
$A$ is Lipschitz in time and $\dot J\le-c$ almost everywhere in time
near $Z$, by \eqref{eq:normal} and \eqref{eq:class}. More explicitly,
the velocity difference from $V$ has label Lipschitz constant at most
$\eta$. Integrating it between two times and differentiating the
position in labels gives
$|A(q,s)-A(q,s')-(s-s')DV(q)|\le\eta|s-s'|$ for every $q$.
Elsewhere $J$ stays positive. Each label thus has at most one zero
in $I$. Fubini and local inversion on $\{J\ne0\}$ give absolute
continuity of the spatial marginal for almost every time.
The spatial marginal may have a singular part at exceptional times,
even at $\ts$.
Integration of the chain rule for $\psi(s,X,\dot X)$ in labels and
time proves \eqref{eq:vp}. Narrow continuity and the moment bound
follow from continuity on a compact domain.

For any bounded measurable weight, \eqref{eq:two} and Lemma~\ref{lem:size} give
\[
 \Lip_q\int_I w F_\e[X^\e]\dd s\le C\|w\|_\infty .
\]
The preceding passage to the limit holds for these weights as well.
Taking the sign of each component of a field difference for two fixed
labels gives
\begin{equation}\label{eq:variation}
 \int_I |F[X](q,s)-F[X](q',s)|\dd s\le C|q-q'|.
\end{equation}
Thus the relative velocity has total variation at most $C|q-q'|$.
For indicators of arbitrary subintervals choose the small bound in
Lemma~\ref{lem:size} to be $\eta/8$ when $W=1$. The label Lipschitz
seminorm of each velocity increment is lower semicontinuous under
uniform convergence. Thus \eqref{eq:osc} holds for $X$ with
$\eta_0=\eta/4$.

\subsection{Uniqueness among sheets}
Let $Y$ be as in Theorem~A(ii) and $t_0$ the last time up to which
the two sheets agree. If $t_0<T'$ and $t_0<\ts$, positive Jacobians
persist locally and \eqref{eq:osgood} extends equality. Suppose then
$\ts\le t_0<T'$. On $[t_1,t_0+l]$, for $l>0$ small, both sheets
satisfy the geometric bounds in \eqref{eq:class} with $2\eta$ by
\eqref{eq:osc} and the strict margins above. Keep the original
$h,t_1$, charts and $\eta_0$. For this competitor fix
$0<\beta\le\min(a/2,\beta_Y)$, where $\beta_Y$ is its label exponent.
Enlarge $B_F,B_*$ once, then choose $l$ with $t_0+l\le T'$.
Take $\alpha=\beta$ up to $t_0$ and $\alpha(s)=\beta-\beta(s-t_0)/(2l)$
thereafter.

For $\Delta=Y-X$ insert a common auxiliary kernel $K_\e$ in
\eqref{eq:stab}, with one consistency error \eqref{eq:cons} for each
unsoftened force. For $t_0\le t'\le t$ use the weights
\[
 w_t(s)=\min(t-s,t-t_0),\qquad w_t(s)-w_{t'}(s)
 \quad(t_1\le s\le t),
\]
extending $w_{t'}$ by zero after $t'$. Use these weights also on
both errors. The force difference vanishes before $t_0$, where the
supremum defining $P(r)$ is attained at $t_0$. An increment straddling
$t_0$ can start at $t_0$ since $\Delta$ vanished earlier. Keeping
$t_1$ retains the positive initial determinant. In the unmatched
initial jump estimate $W\le l\le h$ gives
$Wh^{-\alpha(t)}\le W^{1-a_+}$. Thus \eqref{eq:w1}--\eqref{eq:w2}
hold with factors $l^{1-\beta},l^{1/2-\beta}$ and constants independent
of $l,\e$. Since $b\le C_Y l$ by the label Lipschitz bound on the
velocity, the absorption in \eqref{eq:stability} gives
$b\le C_Y\e^{1/2}$ for fixed small $l$. Let $\e\downarrow0$.
The mean is zero by absolute spacetime integrability and oddness.
This extends equality, a contradiction.

\section{Particles on a cubic lattice}\label{sec:particles}

We compare a particle directly with each label of its initial cell.
Write $L=\log(e/\e)$ and $T_{\rm ext}=\ts+h/2$. On $[0,T_{\rm ext}]$
the ball estimate \eqref{eq:preview}
for $X^\e$, with the bi-Lipschitz estimate before $t_1$, gives
\begin{equation}\label{eq:log2}
 \sup_q\int_0^{T_{\rm ext}}\int
   \frac{\dd q'\dd s}{(\e+|X^\e(q,s)-X^\e(q',s)|)^3}\le CL^2 .
\end{equation}
Indeed the ball of radius $\e$ costs $CL$ and the shell of radius
$2^j\e$ costs $C\log(e/(2^j\e))$ until order one.

Let $Y(q,s)=x_i(s)$ on $q_i+[0,1/n)^3$, choosing the initial
lifts in this cube, and put $D(t)=\sup_{s\le t,q}|Y(q,s)-X^\e(q,s)|$.
Then $\ddot Y=F_\e[Y]$ exactly, and initial position and velocity
errors are at most $C/n$. While $D(t)\le\e/4$, the softened distance
$\e+|z|$ changes by a factor at most two along the segment between
the two pair separations. Integrate the mean value bound for $K_\e$
first in labels and time at fixed $q$. By \eqref{eq:log2},
\[
 \|\dot Y(t)-\dot X^\e(t)\|_\infty\le C/n+CL^2 D(t),\qquad
 D(t)\le C/n+CL^2\int_0^t D(s)\dd s .
\]
The order matters here, since \eqref{eq:log2} places the supremum
outside the time integral. Fix the Gronwall constant $C_G$ in
$D(t)\le Cn^{-1}\exp(C_GL^2)$. For $\e=\exp(-c_0\sqrt{\log N})$
choose $2C_Gc_0^2\le1/12$. Since $L^2\le2+2c_0^2\log N$, the bound
is less than $\e/8$ for large $N$, closing the argument by continuity.
Both errors are $O(N^{-1/6})$. Coupling by $q$ and adding the softened
sheet errors proves Theorem~A(iv) on $[0,T_{\rm ext}]$ for
$0<c\le c_0\theta/2$, enlarging the prefactor for finitely many $N$.

\section{Estimates for comparison with weak solutions}\label{sec:weak}

Retain the sheet on the interval already constructed, but take the
final time in Theorem~A to be $T=\ts+\xi$, with $4\xi<h/2$.
Restrict the lattice estimate to $[0,T]$. Fix $\xi$ sufficiently small
in terms of the reference sheet before choosing any cut-off or exponent.
Use the nested windows
\[
 I_0=[\ts-2\xi,\ts+\xi],\qquad
 I_1=[\ts-3\xi,\ts+3\xi].
\]
The extra time in $I_1$ is used only for the reference sheet.
Write $X_q=X(q,s)$,
$Z_{qq'}=X_q-X_{q'}$. A comparison interval $J_0$ lies either in
$I_0$ or in $[0,\ts-\xi]$. In the latter case all pairs are uniformly
bi-Lipschitz. On $I_1$ use the charts of Section~\ref{sec:geom} with
zero shift. In a local chart $r=|p-p'|$ and for a distant meeting
$r=1$. Use $u(s)$ for the foot.

\subsection{Absolute estimates}
Put $L_b=\log(e/b)$ for $0<b\le1/2$ and define
\[
 H_b(x,s)=\int |x-X_{q'}|^{-2}\ind_{\{|x-X_{q'}|\le b\}}\dd q'.
\]
With $s\in J_0$ in the norms and suprema, uniformly in $q$,
\begin{align}
 \int_{J_0}\int\left(
 \frac{\ind_{\{|Z_{qq'}|\le b\}}}{|Z_{qq'}|^2}
       +\frac{b^2}{(b+|Z_{qq'}|)^4}\right)\dd q'\dd s
 &\le CbL_b,\label{eq:abs}\\
 \|H_b(X_q,s)\|_{L^2(dq\dd s)}&\le Cb^{1/3},\label{eq:smallforce}\\
 \sup_{x,s}\int |x-X_{q'}|^{-2}\ind_{\{|x-X_{q'}|>b\}}\dd q'
 &\le CL_b.\label{eq:trunc}
\end{align}
The first bound holds in either variable and follows by summing
\eqref{eq:preview} below and above $b$. Without the indicator
the first kernel has bounded integral. For \eqref{eq:trunc}, transverse
projection in each slice gives mass at most $Ca^2$ in every ball of
radius $a$, and regular sources have bounded density.
For \eqref{eq:smallforce} the regular contribution is at most $Cb$.
On one slice polar integration bounds the contribution by
\[
 C\ind_{\{|\delta_0|\le Cb\}}
             (1+\log_+(b/|\delta_0|)),\qquad
 \log_+ x=\max(0,\log x),\quad \log_+0=0.
\]
The time integral of its square is at most
$Cb/r$ for $r\ge b$ and $C(1+\log^2(b/r))$ for $r<b$.
Indeed $|\delta_0|\asymp r|s-S_0|$ and
$\int_0^1\log^2 v\dd v<\infty$. At fixed $p'$ integrate these
bounds in the observation coordinates, obtaining $Cb L_b$.
Minkowski in $p'$ gives $C(bL_b)^{1/2}\le Cb^{1/3}$.
Separated slices are harmless for small $b$ and bounded otherwise.

\begin{lemma}\label{lem:path}
Let $Y$ be a $C^1$ path on $J_0$, $Q=Y-X_q$ in a continuous lift,
$|Q|\le\lambda$, $|\dot Q|\le\mu$. For fixed $C_1$, sufficiently
small $\lambda_0$, $0<\kappa\le\lambda\le\lambda_0$ and
$L_\kappa=\log(1/\kappa)\ge1$,
\begin{align}
 &\int_{J_0}\int
 \frac{\ind_{\{\kappa<|Y-X_{q'}|\le C_1\lambda\}}}{|Y-X_{q'}|^2}
             \dd q'\dd s \notag\\
 &\quad\le C\lambda L_\kappa(1+\log_+(\mu/\lambda))
 \le C\big(\lambda L_\kappa\log(2+L_\kappa)+L_\kappa^{-3}\mu\big).\label{eq:path}
\end{align}
\end{lemma}
\begin{proof}
Regular sources cost $C\lambda$. In a contributing chart solve
\eqref{eq:foot} with $Y$ in place of $X_q$ and zero shift.
The new foot differs by $O(\lambda)$ from the old one and the new
height $d(s)$ differs by $O(\lambda)$ from $\delta_0(s)$. If the
chart is distant, a contribution implies a meeting by taking
$(C_1+1)\lambda_0$ small compared with the separation threshold.
When $r\ge C_2(\lambda+\mu)$, differentiation of the foot equation
gives $|\dot d|\ge cr$ with fixed sign. Indeed the relative velocity
changes by $O(\lambda+\mu)$ before the foot correction, and the
correction is at most $C\eta(r+\lambda+\mu)$ by small slope.
Thus the preceding polar integral with $d$ instead of $\delta_0$
costs $C\lambda/r$ in time. The sum is at most $C\lambda L_\kappa$.

On the remaining slices use the truncation to bound the spatial
integral by $CL_\kappa$ per slice. A contribution requires
$|\delta_0|\le C\lambda$, on a set of length at most
$C\min(1,\lambda/r)$. The integral of this minimum up to
$C_2(\lambda+\mu)$ is at most
$C\lambda(1+\log_+(\mu/\lambda))$. For distant meetings the time
bound alone gives $C\lambda L_\kappa$. This proves the first inequality.
For the second split at $\mu/\lambda=L_\kappa^5$, using
$(1+\log x)/x\le C L_\kappa^{-4}$ for $x\ge L_\kappa^5$.
\end{proof}

\subsection{A cancellation on the transverse plane}
Fix a smooth radial cut-off $\zeta$ equal to one on the unit ball
and zero outside the ball of radius two. For $0<R\le1/16$ periodise
the Euclidean function $\zeta(\cdot/R)$ to obtain $\zeta_R$ and put
\[
 A^R=D(K(1-\zeta_R)),\qquad
 |D^j A^R(z)|\le C(R+|z|)^{-3-j}\quad(j=0,1).
\]
We distinguish $A^R$ from the deformation $A$. Let $\Mm$ be the
centred Hardy--Littlewood maximal operator on $\R^2$, the supremum
of disc averages of $|\varphi|$. For nonzero integers $k$ put
\[
 T_k^*\varphi(x)=\sup_{a>0}
 \left|\int_{|v|>a}\frac{e^{ik\arg v}}{|v|^2}\varphi(x+v)\dd v\right|,
 \qquad
 \Hh\varphi=\Mm\varphi+\sum_{k\ne0}|k|^{-3}T_k^*\varphi .
\]
The appendix proves $\|\Hh\|_{m\to m}\le C/(m-1)$ for $1<m\le2$.

\begin{lemma}\label{lem:curve}
Let $P$ range over a compact set of invertible real three by three
matrices. On an interval containing zero let $\gamma(0)=0$,
$\gamma:\R\supset I'\to\R^2$ be $C^1$ with
$\|\gamma'\|_\infty\le C_0$ and $\Var\gamma'\le V_1$.
For any subinterval $J'\subset I'$,
\begin{equation}\label{eq:curve}
 \left|\int_{J'}\int\varphi(u)
 A^R(P(\tau,u-x-\gamma(\tau)))\dd u\dd\tau\right|
 \le C(1+V_1)\Hh\varphi(x)
\end{equation}
provided the arguments on the support have Euclidean norm at most
$1/4$, $I'\subset(-1/4,1/4)$ and $\varphi\in L^1(\R^2)$ is supported
in a fixed disc.
\end{lemma}
\begin{proof}
Write $v=u-x$. The arguments have length comparable to
$|\tau|+|v|$. The smooth part contributes $C\Mm\varphi(x)$, since
the contributing $v$ are bounded. The differentiated cut-off has
size $CR^{-3}$ on $|\tau|+|v|\le CR$ and costs the same.
For the remaining Euclidean kernel $D K_0$ replace the cut-off by
$\ind_{\{|v|>R\}}$. The difference is supported on $|v|\le CR$
and its time integral is bounded by $CR^{-2}$ there, since either
$|\tau|+|v|\ge cR$ or both cut-offs vanish. This also costs
$C\Mm\varphi(x)$.

Consider positive $\tau$ first. For constant slope $b$, $|b|\le C_0$,
write $P_b(\tau,v)=P(\tau,v-\tau b)$. The half-line kernel
\[
 B_b(v)=\int_0^\infty DK_0(P_b(\tau,v))\dd\tau
\]
is homogeneous of degree $-2$, with bounded angular derivatives
through order three, also after one $b$-derivative. This follows by
differentiation at $|v|=1$ under the integral. It has zero mean on
the circle. Indeed integrate over $1<|v|<2$, $\tau>0$ and use
$DK_0(P_b\cdot)=D(K_0\circ P_b)P_b^{-1}$ for the ordinary kernel
off zero. On a wall of radius $a$, arclength and $\dd\tau$ each
scale by $a$, and $K_0$ by $a^{-2}$. Thus the two walls give equal
integrals with opposite signs. The lower cap vanishes by oddness and
the upper cap tends to zero. The same mean property
holds after differentiation in $b$. Fourier expansion on the circle
therefore bounds any radial truncation of $B_b$ against $\varphi(x+v)$
by $C\Hh\varphi(x)$, also for its $b$-derivatives.

For an integral from $0$ to $a$ retain $B_b$ on $|v|\le a$ and
zero outside. On the inner disc the error is at most $Ca^{-2}$,
outside at most $Ca|v|^{-3}$. Both errors against $|\varphi|$ cost
$C\Mm\varphi(x)$ by annuli, also with the truncation $|v|>R$
and for the $b$-derivatives. Taking differences gives the straight
line estimate on any interval.

Now set $b(\tau)=\gamma(\tau)/\tau=\int_0^1\gamma'(s\tau)\dd s$.
It has variation at most $V_1$ on either half-interval. Approximate
it uniformly by step functions without increasing its variation. For
successive values $b_i$ on $[t_{i-1},t_i)$ let $G_b(t)$ be the
truncated straight-line integral from $t_0$ to $t$. The sum is
\[
 G_{b_n}(t_n)+\sum_{i<n}(G_{b_i}-G_{b_{i+1}})(t_i).
\]
The bounds for $G_b$ and its $b$-derivative give
$C(1+\Var b)\Hh\varphi(x)$. For fixed $R$ dominated convergence
is immediate on $|v|>R$. Negative times follow by reversing the
first coordinate. This proves \eqref{eq:curve}.
\end{proof}

\subsection{The operator on labels}
For scalar $\varphi\in L^m(dq)$ put
\[
 S_R\varphi(q)=\sup_{J'\subset J_0}
 \left|\int_{J'}\int A^R(Z_{qq'})\varphi(q')\dd q'\dd s\right|
\]
where the supremum is over intervals. It suffices to take a countable
dense family of endpoints.
\begin{proposition}\label{prop:sing}
For $1<m\le2$,
\[
 \|S_R\varphi\|_m\le \frac{C\log(e/R)}{m-1}\|\varphi\|_m,\qquad
 \|S_R1\|_\infty\le C\log(e/R).
\]
\end{proposition}
\begin{proof}
If $J_0\subset[0,\ts-\xi]$, the regular-source estimate applies to
all pairs. Otherwise work in $I_0$. Regular sources cost $C\log(e/R)$
in both estimates, since
$C(R+|q-q'|)^{-3}$ has both marginal integrals bounded by this
quantity. For a chart use $\varphi_{p'}(u)=(\psi_i\varphi)(p',u)$,
extended by zero. On local slices with $r\le R$ the absolute integral
is bounded by $CR^{-1}\Mm\varphi_{p'}(y)$, since
$|u(s)-y|\le C\eta r$ and
$R+|Z_{qq'}|\ge c(R+|u-y|)$. Without a zero of the height on $I_1$,
$|\delta_0|\ge c\xi r$ on $I_0$ by the distance to the endpoints.
Absorb the fixed $\xi$ in $c$.
For local $r>R$ this gives $Cr^{-1}\Mm\varphi_{p'}(y)$ by the
same annular estimate. Distant slices with no such zero or separated
throughout cost $C\|\varphi_{p'}\|_1$.

Suppose the zero is $s_0\in I_1$ and put $x_0=u(s_0)$,
$q'_0=(p',x_0)$. Freeze the transverse derivative
$B_0=D_uX(q'_0,s_0)$ and set $P(\tau,v)=\tau e_1+B_0v$ in the image frame.
Define $\widehat\tau,\widehat\gamma$ by
\[
 X(q'_0,s)-X(q,s)=P(\widehat\tau(s),-\widehat\gamma(s)).
\]
Both vanish at $s_0$. On $I_1$,
$|\widehat\tau'|\asymp r$, with fixed sign, and
$|\widehat\gamma'|\le Cr$. Indeed at the fixed foot label the
relative velocity has normal component of modulus at least $cr$
by \eqref{eq:rate} and its proof, or by \eqref{eq:separated}
for distant meetings. This remains true throughout $I_1$ by
\eqref{eq:class}, since the normal to $B_0$ differs from the chart
axis by $O(\eta)$. Both derivatives have variation at most $Cr$
by \eqref{eq:variation}, since $|q-q'_0|\le Cr$.

Locally put $w=|u-x_0|$ and $\beta=a/2$. The actual separation, taken in
the reverse order since $A^R$ is even, is
\[
 P(\widehat\tau(s),u-x_0-\widehat\gamma(s))+\mathcal E,\qquad
 |\mathcal E|\le Cw(w^\beta+|s-s_0|).
\]
This follows from spatial H\"older continuity of $DX$ and its time
Lipschitz bound. Both the actual and the linearised separation have
modulus at least $c d_{\rm lin}$, $d_{\rm lin}=r|s-s_0|+w$, by \eqref{eq:foot}--\eqref{eq:cross}
and $|u(s)-x_0|\le Cr|s-s_0|$. Thus the kernel error is bounded by
$C|\mathcal E|d_{\rm lin}^{-4}$, using the two size bounds when the error is
larger than half the linearised separation. Integrating in $s$ bounds
the resulting error by
\[
 C\int|\varphi_{p'}(u)|
 \left(r^{-1}w^{\beta-2}+\min(r^{-2}w^{-1},w^{-3})\right)\dd u
 \le Cr^{-1}\Mm\varphi_{p'}(x_0).
\]
For the last inequality sum annuli at $w=r$ and use bounded support.
In the main term change variable to $\tau=\widehat\tau(s)$.
The derivative of $\gamma(\tau)=\widehat\gamma(s)$ is a quotient
of functions of size and variation $O(r)$ with denominator bounded
below by $cr$. Its size and variation are bounded. The weight
$1/|\widehat\tau'|$ has size and variation $O(1/r)$. Integration
by parts against a primitive and Lemma~\ref{lem:curve} give the
bound
\begin{equation}\label{eq:one}
 Cr^{-1}\Hh\varphi_{p'}(x_0).
\end{equation}
We chose the charts and $\xi$ small enough that the frozen arguments
lie in $B_{1/4}$ and $\widehat\tau(I_1)\subset(-1/4,1/4)$.
Indeed $|u-x_0|\le Cr_0$ and the time displacement is at most
$C\xi$.

It remains to control evaluation at $x_0$. For distant meetings
the observation lies in a half-size chart $j$ by
\eqref{eq:separated}, with normal parallel to that of $i$ up to
$C\eta$ and sign. Use its coordinates $q=(p,y)$. Locally take
$j=i$. For fixed charts and $p,p'$, restrict $y$ to the measurable
set $E$ where the intersection exists in $I_1$. The chart diameters
and time displacement allow a common lift. Subtract the equalities of
positions at two zeros $s_1,s_2$, inserting the first time in the
second pair. With $B_i^{\rm tan},B_j^{\rm tan}$ the three by two
matrices of transverse columns at the centres in a common frame, we obtain
\[
 (B_i^{\rm tan}+O(\eta))\Delta x_0-(B_j^{\rm tan}+O(\eta))\Delta y+
 \int_{s_2}^{s_1}(\dot X(q'_2,s)-\dot X(q_2,s))\dd s=0,
\]
where $q'_2$ is the second frozen foot label. Write $d_2=|q_2-q'_2|$.
Projection onto the normal of $i$ and the fixed sign of the normal
velocity give
\[
 c d_2|s_1-s_2|\le C\eta(|\Delta x_0|+|\Delta y|).
\]
The full velocity integral is at most $Cd_2|s_1-s_2|$. Cancelling
$d_2$ before using any chart-dependent lower bound on distant
separation makes the error $O(\eta)(|\Delta x_0|+|\Delta y|)$.
Absorb it using the uniform lower singular bounds of both matrices.
Thus $|\Delta x_0|\asymp|\Delta y|$, and change of variables gives
\[
 \int_E |H(x_0(y))|^m\dd y\le C\int_{\R^2}|H(u)|^m\dd u .
\]
Take $H=\Hh\varphi_{p'}$. By the appendix the $L^m(\dd y)$ norm
in \eqref{eq:one} is at most $Cr^{-1}(m-1)^{-1}\|\varphi_{p'}\|_m$.
Pass this norm through the $p'$-integral by Minkowski, then apply
Young in $p$ with kernel $C/\max(R,|p-p'|)$ on bounded intervals. Its $L^1$ norm
is $O(\log(e/R))$. For distant meetings integrate in $p'$ by
H\"older on a bounded interval and sum the finite chart pairs.
For $\varphi=1$ the cut-offs on the slices are uniformly smooth
with bounded support. Subtracting the central value inside the unit
disc gives a uniform bound on each $T_k^*$ by circular cancellation,
and the exterior is bounded by the $L^1$ norm. The same integration
in $p'$ proves the sup estimate.
\end{proof}

\section{Uniqueness under the density bound}\label{sec:compare}

\subsection{Coupling by initial position}
Let $g$ be a competitor in Theorem~A(iii). We use the Euclidean
superposition principle in the integrable form of Ambrosio and
Trevisan \cite[Theorem~7.4, p.~18]{AT}. A weakly continuous probability
solution of the continuity equation with Borel vector field $b$ and
$\int\!\int|b|\dd g_s\dd s<\infty$ is the family of time marginals
of a probability on absolutely continuous integral curves.
Embed the torus by a product of circles $\iota:\T^3\to\R^6$.
Apply the theorem in $\R^9$ to the push-forward by $(x,v)\mapsto
(\iota(x),v)$ with field $(D\iota(x)v,E[g_s](x))$ on the image and
zero elsewhere. Choose a Borel force by truncation, assigning zero
where the integral fails. Restriction of smooth tests gives the
Euclidean continuity equation. Narrow continuity gives continuity
against $C_c$. The field is integrable since $D\iota$ is bounded,
the velocity is integrable by assumption and
\[
 \int_0^T\int |E[g_s]|\dd g_s\dd s
 \le M^2\int_0^T\iint |K(Z_{qq'})|\dd q\dd q'\dd s\le CM^2
\]
by \eqref{eq:abs} on finitely many comparison intervals.
The paths stay in the closed embedded space by their marginals at
rational times and continuity.

A sample of the resulting law $\pi$ is a full path $(Y,\dot Y)$
of position and velocity. The latter is absolutely continuous, so that
$Y$ is $C^1$. The label $q=Y(0)$ has law $dq$ and
$\dot Y(0)=u_0(q)$ almost surely. Put $Q=Y-X_q$, lifted from zero.
Use $\pi'$ for the law of an independent primed path. Let $t_2$ be the last
time up to which $Q$ vanishes almost surely, which exists by
continuity and a countable limiting sequence. Suppose $t_2<T$.
Take $T_2=\min(T,t_2+\xi/2)$. If $t_2<\ts-2\xi$ this interval ends
before $\ts-\xi$. Otherwise $[t_2,T_2]\subset I_0$. For $t'\in[t_2,T_2]$,
\begin{equation}\label{eq:pathdiff}
 \dot Q(t')=\int_{t_2}^{t'}\int
       (K(Y-Y')-K(Z_{qq'}))\dd\pi'\dd s .
\end{equation}
Define
\[
 Q_t^*=\sup_{t_2\le s\le t}|Q(s)|,\quad
 V_t^*=\sup_{t_2\le s\le t}|\dot Q(s)|,\quad
 N_m(t)=\|V_t^*\|_{L^m(\pi)},\quad D_m(t)=\int_{t_2}^tN_m(s)\dd s.
\]
Then $\|Q_t^*\|_m\le D_m(t)$ and $N_2(t)\le C_M$. Indeed the
reference part of \eqref{eq:pathdiff} is absolutely bounded by
\eqref{eq:abs}. The other part costs at most
$CM\int_J(1+H_{1/2}(Y(s),s))\dd s$ by domination in $Y'$, where
$J=[t_2,t]$. For $0<b\le1/2$, Cauchy--Schwarz and domination in $Y$
give, by \eqref{eq:smallforce},
\[
 \left\|\int_J H_b(Y(s),s)\dd s\right\|_{L^2(\pi)}^2
 \le |J|\int_J\!\int H_b(x,s)^2\dd\rho_{g_s}(x)\dd s
 \le CM|J|b^{2/3}.
\]
Taking $b=1/2$ proves the claimed bound without assuming a second
velocity moment of $g$. Here and below $C_M$ may depend on $M$.

\begin{proposition}\label{prop:growth}
For all sufficiently large $L$ depending on $X,M$, set
$m=1+1/\log L$. For $t\in[t_2,T_2]$,
\begin{equation}\label{eq:growth}
 D_m(t)\ge e^{-3L}\quad\Longrightarrow\quad
 N_m(t)\le C_M L\log L\,D_m(t).
\end{equation}
\end{proposition}
\begin{proof}
Fix $t$ and put $\kappa=e^{-12L}$. Thus $L_\kappa=12L$ in
\eqref{eq:path}. Absorb factors of 12 into the constants. Choose a fixed $k_0\ge8$
and then $\lambda_0$ as in Lemma~\ref{lem:path} with
$C_1=2k_0$, also requiring $2k_0\lambda_0\le1/16$.
Fix the classes at time $t$ throughout. Round $Q_t^*$ up to the
least $\lambda$ in $\{\kappa 2^j:j\in\Z_{\ge0}\}$ which bounds it.
Put all paths with $\lambda\ge\lambda_0$ in one large class.
There $Q_t^*\ge\lambda_0/2$, with no upper bound required.
On other paths $\lambda\le\kappa+2Q_t^*$. Round $V_t^*$ up similarly
and cap the result $\mu$ at $L^4$. Then $\mu\le\kappa+2V_t^*$,
but $V_t^*\le\mu$ need only hold off the cap. There are $O(L^2)$
classes. For any partition into that many classes,
\begin{equation}\label{eq:classes}
 \sum_{\mathcal C}\|\ind_{\mathcal C}u\|_m
 \le (CL^2)^{1-1/m}\|u\|_m\le C\|u\|_m .
\end{equation}
Indeed $(CL^2)^{1-1/m}=(CL^2)^{1/(1+\log L)}\le C'$.
Let $K_{\mathcal C}$ be a time-integrated nonnegative kernel restricted
to source class $\mathcal C$. If both marginal integrals against the
original path probability are at most $A\lambda_{\mathcal C}$,
H\"older and Fubini give
\[
 \|K_{\mathcal C}\ind_{\mathcal C}\|_m
 \le A\lambda_{\mathcal C}\pi(\mathcal C)^{1/m}.
\]
Summing by \eqref{eq:classes} costs at most $CA\|\lambda\|_m$.
The same applies to $\mu$. Set sizes on excluded paths to zero in
these norms.

We estimate the time supremum in \eqref{eq:pathdiff}. All absolute
estimates below integrate over $[t_2,t]$. The competitor force at
distance at most $\kappa$ costs in $L^m(\pi)$ at most
\begin{equation}\label{eq:tiny}
 CM\left\|\int H_\kappa(Y(s),s)\dd s\right\|_m
 \le C_M\kappa^{1/3}=C_Me^{-4L}
\end{equation}
by the preceding moment estimate with $b=\kappa$, before summing
any classes. On pairs with at
least one large path the remaining absolute kernels have both
marginals at most $C_M L$ by \eqref{eq:abs}, \eqref{eq:trunc}
and domination. Restricting the output to large paths costs
$C_M L\|\ind_{\rm large}\|_m$, and restricting the input costs
the same by the marginal bound. Together these are at most
$C_M L D_m(t)$.

For two other paths put $\lambda_\vee=\max(\lambda,\lambda')$,
$R=k_0\lambda_\vee$, $Z=Z_{qq'}$. Since $|Q-Q'|\le R/4$,
Taylor's formula for $K(1-\zeta_R)$ gives
\begin{align}
 &|K(Y-Y')-K(Z)-A^R(Z)(Q-Q')|\notag\\
 &\quad\le C\left(
  \frac{\ind_{\{|Z|\le2R\}}}{|Z|^2}
 +\frac{\ind_{\{|Y-Y'|\le2R\}}}{|Y-Y'|^2}
 +\frac{\lambda_\vee^2}{(R+|Z|)^4}\right).\label{eq:remainder}
\end{align}
For the first and last terms use \eqref{eq:abs}. On
$\lambda'\le\lambda$ their integral is at most $CL\lambda$
pointwise. On $\lambda'>\lambda$ both marginals on a source class
are at most $CL\lambda'$, since $q,q'$ have uniform laws. This
gives $CL(D_m(t)+\kappa)$ in norm.

\smallskip
\noindent\emph{The competitor term.}
It remains in the middle term to consider distances above $\kappa$.
For $\lambda'\le\lambda$ use domination in $Y'$ and
Lemma~\ref{lem:path} for $Y$ to get
$C_M(\lambda L\log L+L^{-3}V_t^*)$ pointwise.
On $\lambda'>\lambda$ distinguish three cases.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If $V_t^*>\lambda'L^5$, use the actual supremum even above the cap. Apply the first bound in
\eqref{eq:path} to $Y$ with radius parameter $\lambda'$.
For each $\lambda'$ the result is at most $C_M L^{-3}V_t^*$
since $(1+\log x)/x\le C L^{-4}$ for $x>L^5$. There are $O(L)$
radii.
\item If both velocity suprema are at most $\lambda'L^5$, apply
the path bound in both directions, using domination in the variable
being integrated. On the source class of radius $\lambda'$ both
marginals are at most $C_M\lambda'L\log L$.
\item If $V_t^*\le\lambda'L^5<(V_t^*)'$, split using the actual
velocities. On an uncapped source class the output estimate costs
$C_M\lambda'L\log L\le C_M L^{-2}\mu'$. In the other direction
(a) gives $C_M L^{-3}(V_t^*)'$, bounded by $C_M L^{-3}\mu'$ after
rounding up. On the capped source class use only \eqref{eq:trunc}
in both directions, costing $C_M L=C_M L^{-3}\mu'$.
\end{enumerate}
Using \eqref{eq:classes} in (b),(c), the total after
\eqref{eq:tiny} is bounded by
\[
 C_M L\log L\,(D_m(t)+\kappa)+C_M L^{-2}(N_m(t)+\kappa).
\]

\noindent\emph{The linear term at the observation label.}
We remove the larger-radius restriction by absolute estimates before
applying Proposition~\ref{prop:sing} to the signed integral.
In $A^R(Z)Q$ replace $R$ by $k_0\lambda$ and integrate over all
sources. For $\lambda'>\lambda$ the error is supported on
$k_0\lambda\le|Z|\le2k_0\lambda'$ and is at most $C|Z|^{-2}$
there since $|Q|\le\lambda$. This is covered by the first term
of \eqref{eq:remainder}. For added large sources the same bound
without the upper restriction costs $CD_m(t)$ by \eqref{eq:abs}
and the marginal argument. The remaining source integral now uses
$dq'$ alone. Insert $Q(s)=\int_{t_2}^s\dot Q(\sigma)\dd\sigma$
and interchange time integrals. Proposition~\ref{prop:sing} on
$1$ bounds the absolute value uniformly in $t'$ by
$CL\int_{t_2}^t|\dot Q(\sigma)|\dd\sigma$, of norm at most
$CLD_m(t)$.

\smallskip
\noindent\emph{The linear term at the source label.}
In $A^R(Z)Q'$ replace $R$ by $k_0\lambda'$. The analogous error
when $\lambda'<\lambda$ is bounded by
$C|Z|^{-2}\ind_{\{|Z|\le2k_0\lambda\}}$ and costs $CL\lambda$
pointwise. Allowing large output paths adds at most
$C\ind_{\rm large}$ by \eqref{eq:abs}. Group the remaining sources
by radius $b=\lambda'$ and write
\[
 \varphi_{\sigma,b}(q')=
 \mathbb E_{\pi'}[\ind_{\{\lambda'=b\}}\dot Q'(\sigma)\mid q'] .
\]
Take a jointly measurable version by disintegrating the fixed path law
over $q'$. Fix each $b$ before taking the interval supremum.
Inserting the time integral of $\dot Q'$ and using Fubini as before
bounds the supremum by
$\sum_b\int_{t_2}^t S_{k_0 b}\varphi_{\sigma,b}(q)\dd\sigma$,
componentwise.
By Proposition~\ref{prop:sing}, conditional Jensen and
\eqref{eq:classes} the norm is at most
\[
 CL\log L\int_{t_2}^t\sum_b
      \|\ind_{\{\lambda=b\}}\dot Q(\sigma)\|_m\dd\sigma
 \le CL\log L\,D_m(t).
\]
All changes of order for the linear terms are valid at fixed
$\kappa>0$, since the truncated kernels are bounded.

Adding the estimates gives
\[
 N_m(t)\le C_M L\log L\,(D_m(t)+\kappa)
              +C_M L^{-2}N_m(t)+C_Me^{-4L}.
\]
Absorb the finite middle term for large $L$. This proves
\eqref{eq:growth}.
\end{proof}

\subsection{Time needed to leave zero}
By definition of $t_2$, $D_1(T_2)>0$. With $T,\xi$ already fixed
from $X$, choose $L_*$ above the $X,M$ threshold in \eqref{eq:growth}
and so large that $e^{-5L_*/2}<D_1(T_2)$. Put $L_j=2^jL_*$,
$m_j=1+1/\log L_j$. By continuity and $D_{m_j}\ge D_1$ there is
a first time $a_j$ with $D_{m_j}(a_j)=e^{-5L_j/2}$. For $j\ge1$ put
\[
 \theta=\frac{1/m_j-1/m_{j-1}}{1/m_j-1/2}
        =O((\log L_j)^{-2}).
\]
Interpolation first in paths and
then in time gives $D_{m_{j-1}}\le D_{m_j}^{1-\theta}D_2^\theta$.
Since $D_2\le C_M$, at $a_{j-1}$ this yields
\[
 D_{m_j}(a_{j-1})\ge
 (e^{-5L_j/4}C_M^{-\theta})^{1/(1-\theta)}
 \ge e^{-3L_j/2}.
\]
Thus $a_j<a_{j-1}$. On this interval $D_{m_j}'=N_{m_j}$ almost
everywhere and \eqref{eq:growth} applies throughout. Integrating
the logarithmic derivative gives
\[
 a_{j-1}-a_j\ge\frac{1}{C_M\log L_j}.
\]
These lengths have divergent sum, which is impossible. Consequently
$t_2=T$ and the coupled paths agree almost surely, including their
velocities. This proves Theorem~A(iii).

\section{Density by a short wave}\label{sec:dense}

For this section put bars on the classical solution of an arbitrary
nonconstant background potential $\phi_0$, with first crossing time
$\bar t$. No lower bound on the second singular value is assumed.
We construct the wave in Theorem~B and show that its first crossing
precedes $\bar t$. In formulas along a label write
$\bar\rho(q,t)=1/\bar J(q,t)$ for the pulled-back density.

\subsection{Amplification in at least one direction}
For $k\ne0$ put $m=\bar A^{-T}k$ and let $D_k$ be the vector solution
along each label of
\begin{equation}\label{eq:wave}
 \ddot D_k=-\bar H D_k+\bar\rho\,m\frac{m\cdot D_k}{|m|^2},
 \qquad D_k(0)=0,\qquad\dot D_k(0)=k .
\end{equation}
Its scalar contrast $b=m\cdot D_k$ satisfies
\begin{equation}\label{eq:contrast}
 \dot b=\mu|m|^2,\qquad \dot\mu=\bar\rho b/|m|^2,\qquad
 (b,\mu)(0)=(0,1).
\end{equation}
Indeed $\dot m=-\bar S m$. Solve the scalar system first and then
$\dot D_k=\bar S D_k+\mu m$ with zero initial value. Differentiating
$m\cdot D_k$ gives $\dot b$, and a second differentiation of the
vector equation gives \eqref{eq:wave}. The coefficients in
\eqref{eq:contrast} are nonnegative, so
$b\ge\int_0^t|\bar A^{-T}k|^2\dd s$.

\begin{lemma}\label{lem:amplify}
For some $k\in\{2\pi e_1,2\pi e_2,2\pi e_3\}$,
$\sup_{q,t<\bar t}b(q,t)=\infty$.
\end{lemma}
\begin{proof}
Otherwise summing the three bounds gives
$\int_0^{\bar t}|\bar A^{-1}(q,s)|_{\rm HS}^2\dd s\le C$
for every $q$. Put $\tau=\bar t-t$ and $a=\bar J^{1/3}$. The
integrand is at least $3a^{-2}$ by the arithmetic--geometric mean.
For $t\ge\bar t/2$ and $s\in[t-\tau,t]$ the lower bound in
\eqref{eq:theta} gives
\[
 \log\frac{\bar J(s)}{\bar J(t)}
 \le3\log\frac{\bar t-s}{\bar t-t}+C(t-s)\le3\log2+C\bar t.
\]
Thus $C\ge c\tau\bar J(t)^{-2/3}$ uniformly in the label, so
$\bar J\ge c\tau^{3/2}$.
Lemma~\ref{lem:power} gives a uniform limit of $\bar A$ with a
singular value zero somewhere and
$\|\bar H\|_\infty\le C\tau^{-3/2}\ell$, $\ell=1+\log(1+1/\tau)$.
At such a label take a unit vector $e$ killed by the limiting matrix
and set $y=\bar A e$. Then $\ddot y=-\bar H y$, $y(\bar t)=0$.
Starting with bounded $y$, integrate the equation forward for
$\dot y$ and backwards for $y$. Successive bounds are
\[
 |\dot y|\le C\tau^{-1/2}\ell,\quad |y|\le C\tau^{1/2}\ell,\quad
 |\dot y|\le C\ell^3,\quad |y|\le C\tau\ell^3 .
\]
Now $\tau^{-1/2}\ell^4$ is integrable, so $|\dot y|\le C$ and
$|y|\le C\tau$. This contradicts the uniform integral bound since
$\|\bar A^{-1}\|\ge1/|y|$.
\end{proof}

Fix this direction $k$ once, then fix $\delta\in(0,1)$.
The function $B(t)=\max_q b(q,t)$ is continuous and strictly
increasing with a positive lower bound on its rate on compact
subintervals by \eqref{eq:contrast}. Let $\delta B(t_\delta)=1$.
All background quantities are smooth with bounded derivatives up to
a fixed time beyond $t_\delta$ and before $\bar t$. In what follows
constants may depend on the background and $\delta$, independently
of $\eta,l$ unless a dependence is displayed. For small
$\eta>0$ choose $t_1$ by $\delta B(t_1)=1-\eta$ and set
$g(t)=\eta+t_1-t$. Then
\begin{equation}\label{eq:gap}
 1-\delta b(q,t)\ge c g(t)\qquad(0\le t\le t_1).
\end{equation}

\subsection{An approximate sheet and its potential}
Write $\theta_l=lk\cdot q$ and set
\[
 X_a=\bar X+\delta l^{-1}D_k\sin\theta_l .
\]
This has exactly the data of $\phi_l$. With $A_a=DX_a$, $J_a=\det A_a$,
\begin{equation}\label{eq:rankone}
 A_a=\bar A+\delta\cos\theta_l\,D_k\otimes k+O(l^{-1}),\qquad
 J_a=\bar J(1+\delta b\cos\theta_l)+O(l^{-1})
\end{equation}
by the rank-one determinant formula. The errors obey the same
bounds after one time derivative. For $l$ large compared with
$\eta^{-1}$ this is a diffeomorphism with $cg\le J_a\le C$.
Let $\Delta\Phi_a=(X_a)_\#dq-1$ in spatial coordinates.

\begin{lemma}\label{lem:approx}
There are $\eta_*>0$ and an integer $K$ independent of $p$ such that
for $0<\eta\le\eta_*(\phi_0,\delta)$ and $l\ge\eta^{-K}$ one can
choose a smooth potential $\Psi$ satisfying on $0\le t\le t_1(\eta)$
\begin{align}
 \|\nabla^2\Psi\|_\infty&\le C/g,&
 \|\ddot X_a+\nabla\Psi(X_a)\|_\infty&\le Cl^{-2}g^{-1},\label{eq:res1}\\
 \|\nabla\Phi_a-\nabla\Psi\|_{L^p(dx)}
     &\le C_p l^{-2}g^{-K} &&(1<p<\infty).\label{eq:res2}
\end{align}
\end{lemma}
\begin{proof}
Write $\bar q=\bar X^{-1}(x,t)$. In spatial formulas use
$m,b,\bar\rho$ composed with $\bar X^{-1}$, so in particular
$\Delta\bar\Phi=\bar\rho\circ\bar X^{-1}-1$ in the original notation.
Put $\kappa=k\cdot\bar q$ modulo $2\pi$, $\nabla\kappa=m$, $\beta=\delta b$.
For $0\le\beta<1$ let $\Theta(y,\beta)$ invert
$y=\theta+\beta\sin\theta$ on the line, so that
$\Theta(y+2\pi,\beta)=\Theta(y,\beta)+2\pi$. Put
\[
 w=y-\Theta=\beta\sin\Theta,\qquad
 1-w_y=(1+\beta\cos\Theta)^{-1}.
\]
Since $w$ is odd and periodic there is an even mean-zero periodic
$W$ with $W_y=-w$. Take
\[
 P(x,y)=\frac{\bar\rho}{|m|^2}W(y,\beta(x)),\qquad
 \Psi(x)=\bar\Phi(x)+l^{-2}P(x,l\kappa(x)).
\]
Both $W$ and $W_\beta$ are uniformly bounded. For the latter integrate
$|w_\beta|=|\sin\Theta|/(1+\beta\cos\Theta)$ through one period,
using $\dd y=(1+\beta\cos\theta)\dd\theta$. Also
$|w_y|+|w_\beta|\le C/g$. Any fixed finite number of derivatives
of the inverse and of $P$ are bounded by fixed powers of $g^{-1}$
by implicit differentiation. Thus
\[
 \nabla\Psi=\nabla\bar\Phi-l^{-1}\bar\rho\, w m/|m|^2
                       +l^{-2}\nabla_x P,\qquad
 \|\nabla^2\Psi\|_\infty\le C/g ,
\]
taking $K$ sufficiently large. The subscript $x$ holds $y$ fixed.
At $X_a(q)$ the phase is
$l\kappa(X_a)=\theta_l+\delta b(q)\sin\theta_l+O(l^{-1})$
and $\beta(X_a)=\delta b(q)+O(l^{-1})$. Hence
$w=\delta b(q)\sin\theta_l+O(l^{-1}g^{-1})$. Taylor expansion gives
\[
 \nabla\Psi(X_a)=\nabla\bar\Phi(\bar X)
  +\frac{\delta\sin\theta_l}{l}
       \left(\bar H D_k-\frac{\bar\rho\,b m}{|m|^2}\right)
  +O(l^{-2}g^{-1}).
\]
The bracket equals $-\ddot D_k$, proving \eqref{eq:res1}.

For \eqref{eq:res2} we must gain another inverse frequency in the
Poisson equation. Treat the phase $\theta$ and reciprocal frequency
$\nu$ as independent variables. Define
\[
 \widehat X=\bar X(q)+\nu\delta D_k(q)\sin\theta,\qquad
 \bar q(\widehat X)=q+\nu G(q,\theta,\nu).
\]
The quotient $G$ extends smoothly at zero by Taylor's formula.
Consider the map on the product of the torus with the phase circle
\[
 (q,\theta)\longmapsto(x,y)=(\widehat X,\theta+k\cdot G).
\]
At $\nu=0$ it is $(\bar X,\theta+\delta b\sin\theta)$, with
Jacobian at least $cg$. It remains a diffeomorphism for
$|\nu|\le c\eta$ by the determinant bound and degree one.
The inverse has derivatives of each fixed order in $(x,y,\nu)$
bounded by powers of $g^{-1}$, by the inverse matrix formula and
induction. At $\nu=1/l$ on $\theta=lk\cdot q$ we have
$l\kappa(X_a)=\theta+k\cdot G\bmod 2\pi$ since $l$ is an integer.
Conversely every $x$ is $X_a(q)$ for exactly one $q$.

With $(q,\theta)$ the inverse product coordinates at fixed $\nu$, define
\begin{align*}
 \varrho&=1/\det(\bar A+\nu\delta\sin\theta\,D_qD_k
                    +\delta\cos\theta\,D_k\otimes k),\\
 \mathcal E&=\varrho-1-\Delta\bar\Phi
       -(\nu\nabla_x+m\partial_y)\cdot(\nu\nabla_x+m\partial_y)P .
\end{align*}
Then $\mathcal E(x,l\kappa,1/l)=
\Delta(\Phi_a-\Psi)(x)$ by the chain rule. At $\nu=0$ the density
is $\bar\rho/(1+\beta\cos\Theta)$ and the last term subtracted is
$-\bar\rho w_y$, so $\mathcal E(x,y,0)=0$.
Simultaneous reversal of $\theta,\nu$ fixes $\widehat X$ and the
matrix in the determinant and reverses $G,y$. Since $P$ is even,
$\mathcal E(x,-y,-\nu)=\mathcal E(x,y,\nu)$. Thus
$\partial_\nu\mathcal E(x,y,0)$ is odd in $y$ and has a periodic
primitive $F_1$ in $y$. Taylor's formula with the derivative bounds
above gives
\[
 \Delta(\Phi_a-\Psi)=l^{-1}\partial_y F_1(x,l\kappa)
                         +O(l^{-2}g^{-K}).
\]
Writing $U_1=mF_1/|m|^2$, the first term is
$l^{-2}\dive(U_1(x,l\kappa))-l^{-2}(\dive_x U_1)(x,l\kappa)$.
Take $K$ larger than the finitely many powers needed for the Hessian,
two $\nu$-derivatives of $\mathcal E$ and one slow derivative of its
linear coefficient. Take $K>1$ so $l^{-1}\le c\eta$ for small $\eta$.
Then $|U_1|+|D_xU_1|\le Cg^{-K}$. The periodic multiplier
$\nabla\Delta^{-1}\dive$ has smooth degree-zero symbol off frequency
zero, where we set it to zero. Its Calder\'on--Zygmund bound for fixed
$p$ enters $C_p$. The kernel of $\nabla\Delta^{-1}$ is integrable.
This proves \eqref{eq:res2}.
\end{proof}

\subsection{Tracking the wave}
Set $\eta=(\log l)^{-2}$ and now use $X,A,J$ for the true solution
of the perturbed problem, with crossing time $\ts$. We prove on
$[0,t_1]$ that $e_l=X-X_a$ satisfies
\begin{equation}\label{eq:track}
 \|De_l\|_\infty+\|D\dot e_l\|_\infty\le C l^{-1/2}\eta^{-K'}
                                                     =o(\eta).
\end{equation}
Work while the two terms on the left are respectively at most $c_{\rm tr}g$ and $1$,
where $c_{\rm tr}$ is small. Each $X_\lambda=X_a+\lambda e_l$, $0\le\lambda\le1$, then has
Jacobian at least $cg$ and density $\rho_\lambda\le C/g$. Testing the
push-forwards against a smooth function and integrating in $\lambda$ gives
\[
 \rho-\rho_a=-\dive\int_0^1\rho_\lambda(e_l\circ X_\lambda^{-1})\dd\lambda .
\]
Consequently
$\|\nabla\Phi-\nabla\Phi_a\|_p\le C_p g^{-(1-1/p)}\|e_l\|_{L^p(dq)}$
by change of variables. Composition with $X$ costs at most
$(C/g)^{1/p}$. Insert the intermediate fields
$\nabla\Phi_a(X),\nabla\Psi(X),\nabla\Psi(X_a)$ in the equation
for $\ddot e_l$. Lemma~\ref{lem:approx} yields
\[
 \|\ddot e_l\|_p\le (C_p/g)\|e_l\|_p+C_p l^{-2}g^{-K-1}.
\]
The data for $e_l$ vanish and $(t-s)/g(s)\le1$ for $s\le t\le t_1$.
Double integration and Gronwall, then a single integration for the
velocity, give
$\|e_l\|_p+\|\dot e_l\|_p\le C_p l^{-2}\eta^{-K-2}$.

Under the assumed bounds $|A|+|\dot A|\le C$ and
$\|\rho\|_\infty+\|\nabla u\|_\infty\le C/g$. Thus
\eqref{eq:energy} gives $U_j+P_j\le C_j l^j\eta^{-K_j}$
for every fixed integer $j\ge2$, since the initial norm is $O(l^j)$
and $\int_0^{t_1}g^{-1}\dd s\le C+\log(1/\eta)$.
The same bound holds for $X-\id,\dot X$ in $H^{j+1}(dq)$.
Indeed the chain rule gives, with $n=j+1$,
\[
 \|u\circ X\|_{H^n}\le C_n\left(
 \|\nabla u\|_\infty(1+\|X-\id\|_{H^n})
          +\|\rho\|_\infty^{1/2}\|u\|_{H^n}\right)
\]
when $DX$ is bounded. To see this for a term with $i$ derivatives
on $u$ and factors $D^{a_j}X$, $\sum_{j=1}^i a_j=n$, use
Gagliardo--Nirenberg on $\nabla u$ and $DX$ with parameters
$(i-1)/(n-1)$ and $(a_j-1)/(n-1)$, respectively. They sum to one.
Composition of the first factor costs $\|\rho\|_\infty$ to half
its parameter, and weighted arithmetic--geometric mean gives the
display. The order zero term follows by change of variables.
Integrate $\dot X=u\circ X$ and use Gronwall. The explicit $X_a$
obeys the same bounds by differentiation.

Interpolating for $e_l$ and $\dot e_l$ from $L^p$ to $H^{j+1}$
to bound the first derivative in sup norm uses parameter
\[
 \theta=\frac{1/3+1/p}{(j+1)/3-1/2+1/p}.
\]
Take $p=j=12$. Then $\theta=5/47$ and the power of $l$ is
$-2+(j+2)\theta=-24/47<-1/2$. With $\eta=(\log l)^{-2}$ the
fixed logarithmic powers in \eqref{eq:track} leave $o(\eta)$,
strictly improving both assumptions for large $l$. The Jacobian lower
bound and classical continuation carry the solution through $t_1$.

\subsection{The remaining interval}
On $[0,t_1]$, the rank-one term in \eqref{eq:rankone} vanishes
on $k^\perp$. The minimum singular value of $\bar A$ up to $t_\delta$
is positive. By the variational characterisation of singular values
and \eqref{eq:track}, $\sigma_2(A)\ge2c_2>0$ uniformly in $l$.
At $t_1$ we also have $J\ge c\eta$, $|A|+|\dot A|\le C$ and
$|S|\le C/\eta$. Within $C/l$ of a maximiser of $b(\cdot,t_1)$
choose a label with $\cos\theta_l=-1$. At that label
\[
 J(t_1)\le C\eta,\qquad
 \dot J(t_1)=\dot{\bar J}(1-\delta b)-\bar J\delta\dot b+o(1)\le-c
\]
by \eqref{eq:contrast}. Hence \eqref{eq:theta} gives
$h=\ts-t_1\le C\eta$.
Since $t_1<t_\delta<\bar t$ and $\delta$ is fixed, $\ts\le t_1+C\eta
<\bar t$ for all sufficiently large $l$.

Work from $t_1$ while $\|A(t)-A(t_1)\|_\infty\le c_2$ and $t<\ts$.
Then $\sigma_2(A)\ge c_2$. Apply the ratio bound after \eqref{eq:area} starting at $t_1$
with the area maximising at the observation time. Its final area is
at least $c_2^2$, its initial area at most $C$, and
$h|\vartheta(t_1)|\le C$. Therefore $P\le L+C$ there, so
$J(t)\ge cJ(t_1)(\ts-t)/h\ge c(\ts-t)$ with uniform constants.
Put $\tau=\ts-t$. To keep track of the high frequency use
$Y=\log(e+U_2+P_2)$ in \eqref{eq:energy}. Then $Y(t_1)\le C\log l$,
$\dot Y\le C(1+\|\nabla u\|_\infty+1/\tau)$ and
$\|H\|_\infty\le C(1+Y)/\tau$. The positive eigenvalue estimate
of Lemma~\ref{lem:power} starts at $C/\eta$, whose integral costs
$Ch/\eta\le C$. Hence
\[
 Y(t)\le C(\log l+\log(h/\tau))+C\int_{t_1}^t Y(s)\dd s
       \le C'(\log l+\log(h/\tau)).
\]
Twice integrating $\ddot A=-HA$ now gives
$\|A(t)-A(t_1)\|_\infty\le Ch(1+\log l)=o(1)$.
This closes the bound up to $\ts$ and proves $\phi_l\in\G$.

Finally $m_r[\nabla(\phi_l-\phi_0)]\le
C\delta\min((rl)^{-1},rl)$ by the sup and second derivative bounds
on the gradient. The dyadic sum is at most $C\delta$.
For fixed $\delta>0$ the $C^{2,\beta}$ size grows like $\delta l^\beta$.
This proves density at every nonconstant potential. Zero is a limit
of nonconstant potentials and hence also lies in the closure.

\section{Openness in the second-difference norm}\label{sec:open}

Fix now $\phi_0\in\G$ and its classical $X$ up to $\ts$.
Throughout this section $C$ may depend on this fixed solution.

\subsection{Affine approximations}
All scales in sums are dyadic and at most one. For a fixed even smooth
unit-mass bump $\varphi$ supported in the unit ball, put
$\varphi_r=r^{-3}\varphi(\cdot/r)$, periodised on periodic functions. Set
$L_{q,r}=D(g*\varphi_r)(q)$. Write $m_r=m_r[g]$ temporarily.
Adjacent $m_r$ differ by a factor at most two in either direction,
by monotonicity of $rm_r$ and the identity
\[
 \delta_{2h}^2g(q)=\delta_h^2g(q+h)+2\delta_h^2g(q)+\delta_h^2g(q-h),
 \quad \delta_h^2g(q)=g(q+h)+g(q-h)-2g(q).
\]
Evenness and cancellation give
$\|g*\varphi_r-g\|_\infty\le rm_r$ and
$\|D^2(g*\varphi_r)\|_\infty\le Cm_r/r$. Taylor's inequality and
a difference quotient of step $r$ for $g*\varphi_r-g*\varphi_{2r}$
therefore yield, for $|q-q'|\le C_0r$,
\begin{align}
 |g(q')-g(q)-L_{q,r}(q'-q)|&\le Crm_r,\notag\\
 |L_{q,r}-L_{q',r}|+|L_{q,r}-L_{q,2r}|&\le Cm_r .\label{eq:aff}
\end{align}
Use the second term only for $2r\le1$. By telescoping from the
scale of $|v|$ to $R$, if $q',q'+v\in B_{C_0R}(q)$,
\begin{equation}\label{eq:tel}
 |g(q'+v)-g(q')-L_{q,R}v|
 \le C|v|\sum_{|v|/2\le r\le C R}m_r .
\end{equation}
For $|v|>R$ use \eqref{eq:aff} directly at a comparable larger scale
and include the intermediate scales, adjusting the fixed endpoints
by adjacent-scale comparison. We use this locally with $C R<1$.
For periodic $g$, $\|L_{\cdot,1}\|_\infty\le Cm_1$ by its zero
mean and derivative bound. Taking the limit of \eqref{eq:aff} gives
\begin{equation}\label{eq:embed}
 \|Dg\|_\infty\le C[g].
\end{equation}
Together with the mean-zero condition this proves the lower norm
bound in Section~\ref{sec:results}.

To identify the norm, let $P_j$, $j\ge0$, be a smooth even dyadic
Fourier partition on the nonzero frequencies, supported where
$|k|\asymp2^j$. One obtains it by differencing successive dilations
of a smooth radial cut-off equal to one near zero, taking the lowest
block to cover the remaining nonzero modes. The kernels are
periodisations of $2^{3j}\psi(2^j\cdot)$ with $\psi$ even, rapidly
decreasing and of integral zero (the lowest block may be treated
separately). For $g=\nabla\phi$, evenness expresses $P_jg$ as the
integral of half a second difference against this kernel. With
$r=2^{-j}$, the second difference at $h$ is bounded by
$C(1+|h|/r)^2r m_r[g]$ by repeated doubling. Thus
$2^j\|P_jg\|_\infty\le C m_r[g]$ for the annular blocks.
Conversely
\[
 m_r[P_jg]\le C\min(r^{-1},r2^{2j})\|P_jg\|_\infty .
\]
Indeed differentiation twice on the block costs $C2^{2j}$ by
convolution with a cut-off equal to one on that annulus.
Summing in $r$ gives $C2^j\|P_jg\|_\infty$. On the same blocks
$\|P_j\nabla\phi\|_\infty\asymp2^j\|P_j\phi\|_\infty$, by applying
the rescaled smooth multipliers for the gradient and its inverse
$\Delta^{-1}\dive$ on the annulus. The lowest modes are controlled
by the sup norm of the gradient. This proves equivalence with
$\sum_{j\ge0}2^{2j}\|P_j\phi\|_\infty$ on mean-zero functions.

For a map $Y$ put $a_r=m_r[Y]+r$, $D_Y=\sum_r a_r=2+[Y]$ and
$\omega(s,r)=\min(s/r,r/s)$. Use the majorant
\[
 f_s=\sup_r\omega(s,r)^{1/2}a_r .
\]
It satisfies $a_s\le f_s$, $f_r\le\omega(s,r)^{-1/2}f_s$ and
$\sum_s f_s\le CD_Y$, by the triangle inequality for logarithms of
scales and summation of a geometric series. In particular
\begin{equation}\label{eq:env}
 \sum_{r\ge s}(s/r)^j a_r+
 \sum_{r\le C_0s}(r/s)^j a_r\le C f_s\qquad(j=1,2).
\end{equation}
The estimates below also hold for any larger majorant obeying the
same ratio bound.

\subsection{The force at one time}
By \eqref{eq:inputs} and \eqref{eq:rank}, $\sigma_2(DX)\ge c>0$
on the entire closed classical interval. Suppose $Y$ is a smooth
diffeomorphism with
\begin{equation}\label{eq:nearby}
 \|DY-DX(t)\|_\infty\le\eta,\quad 0\le t\le\ts,\qquad
                  \det DY\ge\lambda,\quad 0<\lambda\le1.
\end{equation}
Choose $\eta$ small, then a fixed chart radius $r_0$ small using
the uniform modulus of $DX$. In the charts of
Section~\ref{sec:before} taken at the centres for $DX(t)$,
$DY$ is within $3\eta$ of $\mathrm{diag}(a,B_i)$ on enlarged
balls, with $|a|+\|B_i\|+\|B_i^{-1}\|\le C$. Use a fixed smooth
partition $\psi_i$ supported on balls of radius $r_0$.
The following bound has only one inverse power of the determinant.

\begin{proposition}\label{prop:besov}
For each scale $s$,
\[
 m_s[F[Y]]\le C\lambda^{-1}D_Y f_s,\qquad
 [F[Y]]+\|DF[Y]\|_\infty\le C\lambda^{-1}D_Y^2 .
\]
The constant is independent of $s,t,\lambda,D_Y$ and higher derivatives of $Y$.
\end{proposition}
\begin{proof}
The second conclusion follows by summing the first with the original
majorant and using \eqref{eq:embed}. Since the density is bounded
by $1/\lambda$, $\|F[Y]\|_\infty\le C/\lambda$ by integrability
of $K$. This proves the first conclusion for $s$ above any fixed
small threshold, since $f_s\ge s$.

Take $q_j=q+jh$, $j=-1,0,1$, $|h|\le s$, $x_j=Y(q_j)$ in a common
lift about $x_0=Y(q)$, $x_\pm=x_{\pm1}$. For
$\mathcal D G=G(x_+)+G(x_-)-2G(x_0)$ and
$\mathcal P=\operatorname{conv}\{x_-,x_0,x_+\}$, Taylor's formula gives
\begin{equation}\label{eq:three}
 |\mathcal D G|\le s m_s[Y]|DG(x_0)|+
                             Cs^2\sup_{\mathcal P}|D^2G|.
\end{equation}
For charts at fixed positive distance from $x_0$ this suffices,
as it does for the smooth part of the kernel. In the other charts
choose the lift for which a source lies within $c r_0$ of $x_0$,
$c$ small. For $x\in\mathcal P$ and $|p'|\le2r_0$ the equation
$Y_\perp(p',u)=x_\perp$ has a unique foot $u=u(p';x)$ in the
enlarged chart with $|u|\le3r_0$. Indeed invert first at the
nearby source and then use $|\partial_{p'}u|\le C\eta$.
With $\delta=x_1-Y_1(p',u)$ we have
\begin{equation}\label{eq:pcount}
 \partial_{p'}\delta=-\det DY/\det D_yY_\perp,\qquad
 |\{p':|\delta|\le b\}|\le Cb/\lambda .
\end{equation}
Both $u,\delta$ are uniformly Lipschitz in $x$. For each source
coordinate $y'$,
$|x-Y(p',y')|\asymp|\delta|+|y'-u|$. This holds also on replacing
the graph by the affine map through its foot with any slope $\ell$
within $C\eta$ of the transverse columns $(0,B_i)^T$ (viewed as a
three by two matrix), and along the interpolation between them.
This follows by projecting first on the transverse coordinates
and then on the first coordinate.

For such a slope let $n$ be its unit normal with $n_1>0$,
$g_\ell=|\ell e_1\times\ell e_2|$ with $e_1,e_2$ the standard basis
of the parameter plane.
Fix a smooth radial $\Psi$ equal to one on $|v|\le10r_0$ and
zero on $|v|\ge11r_0$. For small $|z|\le c r_0$ off the plane,
\begin{equation}\label{eq:flat}
 \int\Psi(v)K_0(z-\ell v)\dd v=
       -\frac{n}{2g_\ell}\sgn(n\cdot z)+S_\ell(z),
      \qquad \|S_\ell\|_{C^2}\le C .
\end{equation}
Indeed the full plane field was computed in Section~\ref{sec:layers}.
The removed tail vanishes at zero by oddness with symmetric
truncation, and its first two derivatives converge absolutely
away from the cut-off disc.

For a fixed $p'$ write
$\Phi(x)=\int\psi_i(p',y')K_0(x-Y(p',y'))\dd y'$.
Put $u_j=u(p';x_j)$, $\delta_j=\delta(p';x_j)$ and $d_j=|\delta_j|$.
For each $x_j$, \eqref{eq:pcount} excludes at most one $p'$ with
$d_j=0$ from the off-plane calculation. The original three-dimensional
integrals converge absolutely since $\det DY\ge\lambda$.
We bound $\int\mathcal D\Phi\dd p'$ in two regions.

\smallskip
\noindent\emph{Layers with $d_0\ge C_2s$.}
For $C_2$ large, heights on $\mathcal P$ are comparable to $d_0$.
For $k=1,2$ we have
\begin{equation}\label{eq:farbes}
 \sup_{\mathcal P}|D^k\Phi|\le C\sum_{r\ge d_0} a_r r^{-k}.
\end{equation}
If $d_0$ is bounded below this is immediate. Otherwise let $r_d$
be dyadic comparable to $d_0$. At $x$ use the transverse columns
$\ell$ of $L_{(p',u),r_d}$ for $Y$ and the plane
$L(y')=Y(p',u)+\ell(y'-u)$. With $v=y'-u$, the error in position
is at most $Cr_d m_{r_d}[Y]$ inside $r_d$ by \eqref{eq:aff},
and $C|v|\sum_{r_d\le r\le C|v|}m_r[Y]$ outside by telescoping
to scale $|v|$. The cut-off error from replacing $\psi_i(p',y')$
by $\psi_i(p',u)\Psi(v)$ is at most $C|v|$.
After fixing $x$, freeze this plane before differentiating the kernels
in the observation variable. Its integral costs $C$
by \eqref{eq:flat}. The inner error costs $Cr_d^{-k}a_{r_d}$.
On annuli $|v|\asymp b\ge r_d$ the other errors sum to at most
\[
 C\sum_{b\ge r_d} b^{-k}\sum_{r_d\le r\le Cb}a_r
 \le C\sum_{r\ge d_0}r^{-k}a_r ,
\]
using $|D^{k+1}K_0|\le C|z|^{-3-k}$ and adjacent-scale comparison.
This proves \eqref{eq:farbes}. By \eqref{eq:three},
\eqref{eq:pcount} and \eqref{eq:env} the integrated difference costs
\[
 C\lambda^{-1}\sum_{r\ge s}
         (s m_s[Y]a_r+s^2a_r/r)\le C\lambda^{-1}sD_Y f_s .
\]

\noindent\emph{Layers with $d_0<C_2s$.}
Their measure is at most $Cs/\lambda$. The three feet are within
$Cs$ of one another. Choose $C_{\rm in}$ large relative to that constant
and the diameter bound for $\mathcal P$ divided by $s$.
Use a single slope $\ell$, the transverse part of
$L_{(p',u_0),C_3s}$ for a fixed dyadic factor $C_3\ge 4C_{\rm in}$.
Take three parallel planes
\[
 L_j(y')=Y(p',u_j)+\ell(y'-u_j),\qquad
 |L_j-L_0|\le Cs m_s[Y]
\]
by \eqref{eq:aff}. Put $\psi_*=\psi_i(p',u_0)$. Subtract from
$\Phi(x_j)$ the flat integral with density $\psi_*\Psi(y'-u_0)$
and plane $L_j$. Split the error with a smooth cut-off equal to
one on $|y'-u_0|\le C_{\rm in}s$ and zero beyond $2C_{\rm in}s$.

For the inner error the density change costs
$Cs(1+\log_+(s/d_j))$. By \eqref{eq:tel} with $v=y'-u_j$ the
position error costs at most
\[
 C\sum_{r\le Cs}m_r[Y]\int_{|v|\le2r}
                         |v|(d_j+|v|)^{-3}\dd v
 \le C\sum_{r\le Cs}m_r[Y]\min((r/d_j)^3,1+\log_+(r/d_j)).
\]
Each minimum integrates in $p'$ to at most $Cr/\lambda$ by
\eqref{eq:pcount} (split at $d_j=r$). The density term integrates
on the near layers to at most $Cs^2/\lambda$. Thus the three
inner errors cost at most $Cs f_s/\lambda$ by \eqref{eq:env}.

For the outer error replace $L_j$ by $L_0$. The cost is at most
$Cs m_s[Y]\int_{|v|\ge C_{\rm in}s}|v|^{-3}\dd v\le C m_s[Y]$
per layer, using $v=y'-u_0$. All distances on this region are
bounded below by $c|v|$ for every $x\in\mathcal P$, by the choice
of $C_{\rm in}$ and transverse invertibility. The remaining function
of $x$ is the original layer minus the truncated comparison plane,
both with the same outer cut-off fixed at $u_0$. Its derivatives of
orders $k=1,2$ are bounded by $C\sum_{r\ge s}a_r r^{-k}$ by the outer annulus
calculation in \eqref{eq:farbes}, with slope taken at $C_3s$.
Thus \eqref{eq:three} and $m_s[Y]\le C$ by bounded $DY$ give
$Cf_s$ per layer, again sufficient.

\smallskip
\noindent\emph{Cancellation of the jumps.}
The three flat integrals are \eqref{eq:flat} times $\psi_*$ at
$z_j=x_j-L_j(u_0)=\delta_j e_1+\ell(u_j-u_0)$.
Here $|z_j|\le Cs$ and $|z_++z_--2z_0|\le Cs m_s[Y]$.
Thus the smooth terms give $C(s m_s[Y]+s^2)$ per layer. It remains
to bound
\[
 \int N(p')\big(\sgn\delta_++\sgn\delta_--2\sgn\delta_0\big)\dd p',
 \qquad N(p')=-\psi_* n/(2g_\ell).
\]
We can integrate over the full chart, since unequal signs imply
$d_0<C_2s$. Where the coefficient is nonzero, unequal signs force
$q$ to be within $Cs$ of the source support. Indeed on one of
the segments of labels from $q$ to $q\pm h$ the height at $Y$ must
vanish. The transverse inverse exists along the segments since
$|Y(q+\theta h)-x_0|\le Cs$ for $|\theta|\le1$, whether or not the
images lie in $\mathcal P$. Injectivity identifies the intermediate
label with its foot label, within $Cs$ of $(p',u_0)$.

Thus whenever the integral is nonzero the enlarged chart contains
all three observation labels. On $[-2r_0,2r_0]$ the zeros are their
$p$-coordinates $p_j=p_0+jh_1$. By \eqref{eq:pcount}, in oriented
coordinates the signs on the support are exactly those of $p_j-p'$.
Extend $N$ by zero beyond the support in $p'$. The two intervals each
have label length $|h_1|$, so the integral is bounded by
\[
 2\int_0^{|h_1|}|N(p_0-v)-N(p_0+v)|\dd v
       \le Cs(m_s[Y]+s).
\]
In fact the central feet move by $O(s)$, the smooth cut-off changes
by $O(s)$ and the common-scale slopes by $O(m_s[Y])$ by
\eqref{eq:aff}.
This proves the required bound on the jump term. Summing the chart
estimates and dividing by $s$ proves the proposition.
\end{proof}

\subsection{Continuous dependence on compact classical intervals}
Let $\widehat X$ denote the classical sheet of a smooth potential
$\widehat\phi$ approaching $\phi_0$ in $\B$. Write
$D_X=\sup_{t\le\ts}[X(t)]$, $D_V=\sup_{t\le\ts}[\dot X(t)]$,
finite by \eqref{eq:inputs}. For any fixed $t_1<\ts$ we claim that
the perturbed sheet exists beyond $t_1$ and
\begin{equation}\label{eq:compact}
 \sup_{t\le t_1}([\widehat X-X]+[\dot{\widehat X}-\dot X])\longrightarrow0 .
\end{equation}
Work while $\|D\widehat X-DX\|_\infty\le\eta_1\le\eta$ and
$[\widehat X]\le D_X+1$. Choose $\eta_1$ so the perturbed Jacobian
is at least a fixed $\lambda>0$ on this interval.
Let $\widehat f_s(t)$ be the majorant constructed above for
$\widehat X(t)$ and let $e_s$ be the same construction for
$\nabla\widehat\phi$. The integral equation and
Proposition~\ref{prop:besov} give
\[
 m_r[\widehat X(t)]+r
 \le C(r+m_r[\nabla\widehat\phi])
                +C_{t_1}\int_0^t\widehat f_r(u)\dd u .
\]
Multiply by $\omega(s,r)^{1/2}$, take the supremum in $r$ and
apply the ratio bound. Gronwall gives $\widehat f_s(t)\le C_{t_1}e_s$.
The sum of $e_s$ over $s\le b$ is bounded by the corresponding
tail for $\nabla\phi_0$ plus $C\|\widehat\phi-\phi_0\|_{\B}$,
by subadditivity and the geometric sum. The same tail control
therefore holds up to a fixed factor for the sheets and their forces.

By \eqref{eq:osgood} the uniform distance of the two sheets tends
to zero, and so does that of the forces. Indeed the initial velocity
error tends to zero and comparison with
$y'=C_{t_1}y\log(e/y)$ starting at a constant times this error gives
uniform convergence on the fixed interval. For $s>b$ use
$m_s[g]\le4\|g\|_\infty/s$. First choosing $b$ small and then the
data close proves convergence of the summed seminorms for the sheets
and forces. Integration gives the velocity assertion.
By \eqref{eq:embed} these conclusions improve the two thresholds.
The sums are continuous in time on smooth intervals by
$m_r[g]\le r\|D^2g\|_\infty$, and the lower Jacobian bound prevents
breakdown. This proves \eqref{eq:compact}.

\subsection{Uniform control until the perturbed crossing}
Write $\widehat A=D\widehat X$, $\widehat J=\det\widehat A$ and
$\widehat t$ for the perturbed crossing time. Fix $\eta$ in
\eqref{eq:nearby} below half the uniform lower bound for $\sigma_2(DX)$
and choose the chart radius once for the reference solution.
By \eqref{eq:normal} and
continuity there are $c_1,c_4>0$ such that for $t$ sufficiently
close to $\ts$ from the left,
\[
 J(q,t)\le3c_4\quad\Longrightarrow\quad \dot J(q,t)\le-4c_1 .
\]
Choose $0<h\le1$ small enough for the strict inequalities below,
$t_1=\ts-h/2$, $T_0=\ts+h/2$. Then fix $\mu\ll h$. By
\eqref{eq:compact} and \eqref{eq:embed} take a neighbourhood of
$\phi_0$ excluding zero in which both seminorm errors and both
derivative errors at $t_1$ are at most $\mu$.

Let $t_3\le\min(\widehat t,T_0)$ be maximal such that on $[t_1,t_3)$
\begin{align*}
 \|\widehat A-\As\|_\infty&\le\eta,\qquad
 N(t):=\sum_r\sup_{t_1\le u\le t}(m_r[\widehat X(u)]+r)\le D_X+4,\\
 \dot{\widehat J}&\le-c_1\quad\text{where }\widehat J\le c_4 .
\end{align*}
These hold initially with strict margins. Once below $c_4$ the
determinant decreases at rate at least $c_1$. Integrating up to
$v<t_3$ and letting $v\uparrow t_3$, positivity gives
$\widehat J(q,u)\ge c_1(t_3-u)$ below threshold. Above it use
$t_3-u\le1$. Thus with $c=\min(c_1,c_4,1)$ the lower bound
$c(t_3-u)$ holds everywhere. Form $f_r^t$ from the suprema defining
$N(t)$, so $\sum_r f_r^t\le CN(t)$. For each $u\in[t_1,t]$ apply
Proposition~\ref{prop:besov} with this majorant and $\lambda=c(t_3-u)$.
Since $(s-u)/(t_3-u)\le1$ for $u\le s\le t$, twice integrating
and taking the supremum at each scale gives
\[
 N(t)\le D_X+2+\mu+h(D_V+\mu)+Ch(D_X+4)^2<D_X+3 .
\]
Here $\sum_r r=2$. The derivative bound in the same proposition
gives
\begin{align}
 \|\widehat A(t)-\As\|_\infty&\le\mu+Ch<\eta/2,\notag\\
 \|\dot{\widehat A}(t)\|_\infty&\le C(1+\log(h/(t_3-t))).\label{eq:logvel}
\end{align}
The constants in these last estimates are independent of $h,\mu$
and the higher derivatives of the perturbed datum.

Differentiate the determinant twice. The term involving acceleration
is exactly
\[
 (\cof\widehat A):D F[\widehat X]
       =\widehat J\,(\dive E[\widehat f])\circ\widehat X
       =\widehat J-1 ,
\]
where $\widehat f=(\widehat X,\dot{\widehat X})_\#dq$.
The other terms are bounded by $C|\widehat A||\dot{\widehat A}|^2$.
Since
\[
 \int_{t_1}^{t_3}(1+\log(h/(t_3-t)))^2\dd t
 \le h\int_0^1(1+\log(1/z))^2\dd z=5h ,
\]
\eqref{eq:logvel} gives $\int_{t_1}^{t_3}\|\ddot{\widehat J}\|_\infty\dd t\le Ch$.
Where $\widehat J(t_1)\le2c_4$, the initial derivative is at most
$-4c_1+C\mu$ and remains below $-2c_1$. The other labels stay
above $3c_4/2$, since the total change in determinant is $O(h)$.
All three bounds improve, so $t_3=\min(\widehat t,T_0)$.

Fix $q\in Z$ and put $b=-\dot J(q,\ts)>0$. At this label
$\widehat J(t_1)\le(b+o(1))h/2+C\mu$ and on this interval
$\dot{\widehat J}\le-b+o(1)+C\mu+Ch$ as $h\downarrow0$.
If $t_3=T_0$, the determinant would be negative near $T_0$ for
small $h$ and then $\mu$ sufficiently small compared with $h$.
Hence $\widehat t<T_0$. Up to $t_1$ use \eqref{eq:compact}, and
from $t_1$ to $\widehat t$ use \eqref{eq:logvel} and the bound
on $\widehat A-\As$. Together they keep $\sigma_2(\widehat A)$
uniformly positive. This proves openness and completes Theorem~B.

\appendix
\section{Constants for the planar maximal operators}\label{app:cz}

We supply the quantitative bounds used in
Proposition~\ref{prop:sing}. On $\R^2$, for $1<m\le2$ and
$k\in\Z\setminus\{0\}$, they are
\begin{equation}\label{eq:max}
 \|\Mm\|_{m\to m}\le C/(m-1),\qquad
 \|T_k^*\|_{m\to m}\le C(1+|k|)/(m-1).
\end{equation}

For $\Mm$ the usual disjoint-ball selection gives
$|\{\Mm f>\lambda\}|\le C\|f\|_1/\lambda$. Cover a compact
subset by finitely many balls of average above $\lambda$, select
disjoint balls in order of decreasing radius and triple the selected
balls to cover the subset. Apply this to $f\ind_{\{|f|>\lambda/2\}}$
and integrate $m\lambda^{m-1}\dd\lambda$ to obtain the first
bound, and a fixed bound at each $m>1$.

Divide the kernel $e^{ik\arg v}/|v|^2$ in $T_k^*$ by $1+|k|$ and
call the resulting kernel
$K$. It satisfies $|K(v)|\le C|v|^{-2}$,
$|\nabla K(v)|\le C|v|^{-3}$ and has zero circular mean with
absolute constants. Let $T$ be its principal value operator.
Its $L^2$ bound is uniform. In the Fourier multiplier
of any annular truncation at frequency $\xi\ne0$ subtract one from the
exponential on $|v|\le|\xi|^{-1}$. This costs at most
$C|\xi|\int_0^{|\xi|^{-1}}\dd r$. On the remaining annulus integrate
by parts along $\xi/|\xi|$, obtaining $C/(|\xi|r_0)$ from the
boundary circles and the derivative integral, where
$r_0\ge|\xi|^{-1}$ is the inner radius. These estimates also give
convergence at both ends, so Plancherel applies.

Start with $f\in L^1\cap L^2$. At height $\lambda$
take maximal dyadic squares $Q$ with average of $|f|$ above
$\lambda$. Their total area is at most $\|f\|_1/\lambda$ and
their averages at most $4\lambda$. Off their union $|f|\le\lambda$
almost everywhere by dyadic differentiation. Replace $f$ on each
square by its average to obtain $g$ and write
$f=g+\sum b_Q$. Then $\|g\|_2^2\le4\lambda\|f\|_1$,
$\int b_Q=0$, $\sum\|b_Q\|_1\le2\|f\|_1$. Off the concentric
fivefold square, subtract the kernel at the centre to get
\[
 \int_{\R^2\setminus5Q}|Tb_Q|\le
 C\|b_Q\|_1\int_{|x|>c\,\mathrm{diam}(Q)}
                      \mathrm{diam}(Q)|x|^{-3}\dd x\le C\|b_Q\|_1 .
\]
Chebyshev for $Tg$ and this estimate for the rest give weak
type $(1,1)$ uniformly. The proof applies to the adjoint as well.
Splitting at $|f|=\lambda$ and using weak $(1,1)$ on the large
part and strong $(2,2)$ on the small part, distribution integration
gives a fixed $L^{3/2}$ bound. By duality $T$ is bounded on $L^3$.

Write $T_r f(x)$ for the normalised integral over $|v|>r$ and
$T^*f=\sup_{r>0}|T_r f|$. Put $B=B(x,r/2)$ and split $f=f_1+f_2$
inside and outside $B(x,r)$. For $y\in B$ the difference of
$T_r f(x)$ and $Tf_2(y)$ is at most $C\Mm f(x)$ by the
kernel derivative bound summed over outer annuli. Weak $(1,1)$
shows $|Tf_1(y)|\le C\Mm f(x)$ outside a subset of $B$ of
measure less than $|B|/3$. On another subset of measure at least
$2|B|/3$,
$|Tf(y)|\le C(\Mm(|Tf|^{1/2})(x))^2$ by Markov's inequality.
Choosing a common point gives
\[
 T^* f\le C\left(\Mm f+(\Mm(|Tf|^{1/2}))^2\right).
\]
This yields a uniform strong $L^3$ estimate and a uniform weak
$(1,1)$ estimate. For the latter, if $|\{|u|>t\}|\le A t^{-2}$,
then $\int_{|u|>t/2}|u|\le CA/t$ by layer integration, so
$|\{\Mm u>t\}|\le CA/t^2$. Apply this to $u=|Tf|^{1/2}$.
All estimates extend by approximation, using first a countable
family of truncations and then continuity in the radius.

Finally, for this normalised maximal truncation split $f$ at
$|f|=\lambda$, use weak $(1,1)$ above the split and strong $(3,3)$
below. Integrating the distribution inequality gives
\[
 \|T^* f\|_m^m\le Cm\left((m-1)^{-1}+(3-m)^{-1}\right)\|f\|_m^m .
\]
Restoring $1+|k|$ proves \eqref{eq:max}. Since
$\sum_{k\ne0}|k|^{-3}(1+|k|)<\infty$, the asserted estimate
for $\Hh$ follows.

\end{document}